\documentclass[11pt,a4paper,reqno]{amsart}
\PassOptionsToPackage{expansion=false}{microtype}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[width=153mm,height=233mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{163C54}
\definecolor{sea}{HTML}{006864}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
 pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]

\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\theoremstyle{remark}

\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the eighty-ninth paper in the series \emph{Complex Geometry of Integers}.}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Dom}{\operatorname{Dom}}
\newcommand{\id}{\mathbf 1}
\newcommand{\cl}{c_\theta}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\fm}{\frac{\dd \xi}{2\pi}}
\newcommand{\dm}{\frac{\dd x\,\dd \xi}{2\pi}}
\newcommand{\ip}[2]{\langle#1,#2\rangle}
\newcommand{\Cq}{C_{\theta,q}}
\newcommand{\Mq}{M_{\theta,q,r}}
\newcommand{\Nq}{N_{\theta,q}}

\newcommand{\Tt}{\mathcal T}
\newcommand{\Kk}{\mathcal K}

\newcommand{\rang}{\operatorname{ran}}
\newcommand{\pv}{\operatorname{pv}}
\newcommand{\sign}{\operatorname{sgn}}
\newcommand{\hex}[1]{\href{https://hexagonmath.org/abs/#1}{Hexagon~#1}}

\allowdisplaybreaks[1]
\title[Simultaneous singular values for fractional powers]{CGI 89 --- Simultaneous singular values and sharp Schatten constants for fractional powers}
\hypersetup{pdftitle={CGI 89 — Simultaneous singular values and sharp Schatten constants for fractional powers}}
\begin{document}
\begin{abstract}
We characterize, up to absolute factors, the lower bounds on
singular values that one low-rank perturbation of a fractional
matrix power can attain simultaneously. The characterization is
uniform in the power and the rank. A real positive rank-one update
and its direct sums realize all admissible bounds. We determine the
best H\"older constant from \(S_{\theta q}\) to \(S_q\) for the power
\(x^\theta\) on positive matrices up to a relative \(o(1)\) as
\(q\downarrow0\). We obtain the same equivalent for rectangular
quasicommutators under a rank and operator norm constraint. In
the square-root case, optimizing the entire Schatten quasi-norm
gives a fraction \(\ee^{-\gamma/2}/2\) of the bound obtained by
optimizing each singular value separately. For a prescribed dimension
we compute a correction in terms of the entropy of a truncated
density. It gives the dimension needed for any fixed fraction
of the optimum. We also obtain a sharp equivalent for the largest
product of the first \(m\) singular values after taking its
\(m\)th root. Near maximizers obey a local arcsine law. For several
exponents tending to zero at fixed ratios, we
determine the best common efficiency and the full interval of
efficiencies compatible with optimality at other exponents.
The formulas involve the information capacity of an explicit
family of densities.
\end{abstract}
\maketitle

\section{One input at several ranks}\label{s:main}

Consider a real positive semidefinite matrix \(B\) and a unit vector
\(u\). How large can the singular values of
\[
 (B+uu^*)^\theta-B^\theta,\qquad 0<\theta<1,
\]
be at several specified indices? Even two indices compete. Take
\[
 H=\diag(1/2,1/10),\qquad
 Q=\begin{pmatrix}9/20&\sqrt{21}/6\\ \sqrt{21}/6&29/20\end{pmatrix},
 \qquad u=\begin{pmatrix}\sqrt{7/10}\\ \sqrt{3/10}\end{pmatrix}.
\]
Then \(\det Q=83/1200\) and \(QH+HQ+H^2=uu^*\). At \(B=Q^2\)
the square-root difference is \(H\). Increasing its first singular
value to the individual maximum 1 forces all the others to vanish,
by the trace bound below. We ask for the general restriction on a
list of target values. Its effect persists in the small-exponent
asymptotics of Schatten quasi-norms.

Let \(A,B\) be positive semidefinite matrices, possibly of
different orders. A matrix \(X\) maps the space of \(B\) into
that of \(A\). Write
\begin{equation}\label{e:class}
 D=AX-XB,\quad Y=A^\theta X-XB^\theta,\quad
 \|X\|\le1,\quad\|D\|\le1,\quad\rank D\le r .
\end{equation}
Here \(r\ge1\) is an integer and \(\|\cdot\|\) is the operator norm.
There is no common upper bound on the spectra. Write \(s_k=s_k(Y)\)
in decreasing order with zeros appended. The error of best
approximation by matrices of rank less than \(k\) is \(s_k\).
Set
\[
 \beta=1-\theta,\qquad
 \cl=\frac{\sin(\pi\theta)}{\pi},\qquad R_n=\sqrt{\theta\beta n}.
\]

\subsection{A simultaneous bound}
Use the initial segment \(I_*=\{n\ge1:R_n<1\}\), followed by
\begin{equation}\label{e:blocks}
 I_j=\{n:2^j\le R_n<2^{j+1}\},\quad j\ge0,\qquad
 h_n=\cl(\beta/R_n)^\theta\ee^{-2\pi R_n}\quad (R_n\ge1).
\end{equation}
For a list \(d=(d_k)_{k\ge1}\) of nonnegative targets, let
\(b_n=\max_{r(n-1)<k\le rn}d_k\). Define
\begin{align}
 P_*(b)&=\begin{cases}
 \displaystyle\sum_{n\in I_*}\max_{\substack{i\in I_*\\i\ge n}}b_i,
              &\theta\le1/2,\\[2mm]
 \displaystyle\max_{n\in I_*}n^2 b_n,&\theta>1/2,
 \end{cases}\nonumber\\
 P_\infty(b)&=\left(\sum_{j\ge0}\max_{n\in I_j}
               (b_n/h_n)^{1/\theta}\right)^\theta,\qquad
 P(d)=\max\{P_*(b),P_\infty(b)\}.\label{e:price}
\end{align}
For a finite list extend by zeros. The decreasing majorant on
\(I_*\) matters. A single unit target at its last index forces a
unit lower bound throughout that segment.

\begin{thm}[Simultaneous attainability]\label{t:price}
There are absolute constants \(c,C>0\) with the following properties.
Every input in \eqref{e:class} satisfies \(P((s_k))\le C\).
If \(P(d)\le1\), a single input satisfies \(s_k\ge c d_k\) for every
\(k\). For a finite list one can use \(X=I\) and \(r\) identical
copies of a real positive rank-one update of a finite matrix.

For infinite lists we allow positive self-adjoint operators
with \(X\Dom B\subset\Dom A\) and \(D\) extending to a bounded
operator as in \eqref{e:class}. Then \(Y\) has a compact extension
and the same assertions hold, with a possibly unbounded background
in the construction.
\end{thm}

Thus at any collection of positions drawn from \(J\) distinct
blocks \(I_j\) outside \(I_*\), the largest common multiplier of
the corresponding \(h_n\) is comparable to \(J^{-\theta}\).
Taking all positions through \(n=N\) outside \(I_*\) costs a
factor comparable to \((\log N)^{-\theta}\) for fixed \(\theta\)
as \(N\to\infty\). For every fixed infinite input
\(s_{r(n-1)+1}/h_n\to0\). At a single \(n\) the
order \(h_n\) is attained. In the proof we use the equivalent
large-index estimate
\begin{equation}\label{e:target}
 s_{r(n-1)+1}\le C h_n a_j^\theta\quad(n\in I_j),\qquad
 a_j\ge0,\qquad\sum_j a_j\le1 .
\end{equation}
The numbers \(a_j\) depend on the input. The constant in
\eqref{e:target} lies outside the power.

\subsection{The small-exponent constant}
Write \(\|T\|_q=(\tr |T|^q)^{1/q}\). For \(0<q\le1\) put
\[
 \Cq=\sup_{B\ge0,\ \|u\|=1}\|(B+uu^*)^\theta-B^\theta\|_q,\qquad
 \Mq=\sup_{\eqref{e:class}}r^{-1/q}\|Y\|_q .
\]
In these definitions we take suprema over finite matrices.

\begin{thm}[Sharp equivalent]\label{t:q}
The optimal constant in
\begin{equation}\label{e:holder}
 \|A^\theta-B^\theta\|_q\le \Cq\|A-B\|_{\theta q}^{\theta},
                      \qquad A,B\ge0,
\end{equation}
is \(\Cq\). As \(q\downarrow0\), uniformly in \(0<\theta<1\) and
\(r\ge1\),
\begin{equation}\label{e:sharp}
 \Cq\sim\Mq\sim
 4\pi^2\cl\,\pi^{-\beta}
 \left(\frac{\beta q}{\ee}\right)^\theta
 \left(\frac{1}{2\pi^2\theta\beta q^2}\right)^{1/q}.
\end{equation}
\end{thm}

Here and throughout, \(\sim\) means that the ratio tends to one.
For general \(X\) the normalization in \eqref{e:class} uses
\(\rank D\) and \(\|D\|\). Inequality \eqref{e:holder} concerns the
difference of two powers. Taking a \(q\)th root in
\eqref{e:sharp} requires relative error \(o(q)\) in the power sum.

\begin{cor}[Loss from separate optimization]\label{c:gap}
For \(\theta=1/2\) let \(E_{k,r}\) be the supremum of \(s_k\)
under \eqref{e:class} with \(X=I\). Then
\[
 \frac{\sup_{\eqref{e:class},\,X=I}\|Y\|_q}
      {(\sum_{k\ge1} E_{k,r}^q)^{1/q}}
 \ \longrightarrow\ \tfrac12\ee^{-\gamma/2}
        =0.374653\ldots
\]
uniformly in \(r\), where \(\gamma\) is Euler's constant.
\end{cor}

\subsection{How much does a dimension limit cost?}
Let \(\Mq(m)\) restrict the shorter matrix dimension in
\eqref{e:class} to at most \(m\), so that
\(\min(\dim A,\dim B)\le m\). Use \(\Cq(m)\) for the rank-one
positive problem in dimension at most \(m\).
There is a second way to impose a limit. Keep the dimensions
arbitrary and retain the first \(m\) singular values. Put
\[
 \widehat M_{\theta,q,r}(m)
 =\sup_{\eqref{e:class}}\left(\frac1r\sum_{j=1}^m s_j^q\right)^{1/q}.
\]
For \(t>0\), define the following functions on \(y\ge0\).
\begin{equation}\label{e:entropy}
 w_t(y)=(\ee^{-y}-\ee^{-t})_+,\qquad
 F_t=1-(1+t)\ee^{-t},\qquad \varrho_t(y)=w_t(y)/F_t .
\end{equation}
Thus \(F_t\) is the integral of \(w_t\) and \(\varrho_t\) is a probability
density. Write \(\mathfrak h_t=-\int \varrho_t\log \varrho_t\) for its
differential entropy, using \(0\log0=0\).

\begin{thm}[Dimension]\label{t:dim}
Put
\[
 L=\log(1/q),\qquad R=2\pi\sqrt{\theta\beta m/r},\qquad
 t_m=qR .
\]
As \(q\downarrow0\) and \(R\to\infty\), uniformly in
\(0<\theta<1,\ r\ge1\) and \(m\), with \(t=t_m\),
\begin{equation}\label{e:entropyconstant}
 \frac{\Mq(m)}{\Mq}
     = F_t^{\,1/q}\exp\{\theta(1-\mathfrak h_t)\}(1+o(1)).
\end{equation}
There is no lower bound on \(t\).
For \(q\downarrow0\) and \(-\infty\le z\le\infty\),
\begin{equation}\label{e:gumbel}
 t_m-L-\log L\longrightarrow z
 \quad\Longrightarrow\quad
 \frac{\Mq(m)}{\Mq}\longrightarrow\exp(-\ee^{-z}).
\end{equation}
For \(0<\eta<1\) the smallest \(m\) at which the ratio reaches
\(\eta\) satisfies
\[
 2\pi q\sqrt{\theta\beta m/r}
      = L+\log L-\log(-\log\eta)+o(1).
\]
All three assertions hold also with \(\widehat M_{\theta,q,r}(m)\)
in the numerator and for \(\Cq(m)/\Cq\) with \(r=1\).
\end{thm}

At fixed \(t\), the fraction of the power sum that survives
tends to \(F_t\). At \(t=1\) this is about \(0.26424\).
For the square root the multiplier of \(F_1^{1/q}\) in the
quasi-norm is about \(1.87626\). It comes from reallocating
the positive spectral mass inside the dimension limit. As
\(t\to\infty\), \(\varrho_t\) tends to the exponential density of
mean one and \(\mathfrak h_t\to1\). Retaining a fixed fraction
of the quasi-norm requires a missing fraction of order \(q\)
in the power sum.

\begin{cor}[Geometric means]\label{c:det}
As \(R=2\pi\sqrt{\theta\beta m/r}\to\infty\), uniformly in
the parameters,
\begin{equation}\label{e:det}
 \sup_{\eqref{e:class}}\left(\prod_{j=1}^m s_j\right)^{1/m}
 \sim 4\pi^2\cl\,\pi^{-\beta}
       \left(\frac{2\beta}{R\sqrt{\ee}}\right)^\theta
                   \ee^{-2R/3}.
\end{equation}
The same equivalent holds for the supremum of
\(|\det(A^\theta-B^\theta)|^{1/m}\) under \eqref{e:class}
with \(X=I\) in dimension
\(m\), even if one requires \(A-B\ge0\) and real symmetric
matrices. In the square-root case, dividing this last optimum
by \((\prod_{j=1}^m E_{j,r})^{1/m}\) gives the limit
\(1/\sqrt{2\ee}=0.428881\ldots\).
\end{cor}

\begin{thm}[Spectral laws]\label{t:laws}
Fix \(0<\theta<1\). Let \((B,u)\) be a sequence of finite positive
rank-one problems with \(\|u\|=1\) whose quasi-norms divided by
\(\Cq\) tend to one as \(q\downarrow0\). Put
\(\mu(S)=\ip{E_B(S)u}{u}\), where \(E_B\) is the spectral
resolution. With \(a=\theta q,\ b=\beta q\) one has
\begin{align}
  \mu((\ee^{t/b},\infty))&\longrightarrow\ee^{-t}
                     &&(t\ge0),\label{e:law1}\\
  a\log\mu([0,\ee^{-t/a}])&\longrightarrow-t/2
                     &&(t>0).\label{e:law2}
\end{align}
The second limit is locally uniform. There is also a local
law. Choose \(x<0\) with probability density \(a\ee^{ax}\)
and define the random probability on \([0,1]\)
\begin{equation}\label{e:arcs}
 \eta_x=\frac{\displaystyle\int
        (t+\ee^x)^{-1}\delta_{\ee^x/(t+\ee^x)}\dd\mu(t)}
          {\displaystyle\int (t+\ee^x)^{-1}\dd\mu(t)} .
\end{equation}
Then, weakly in probability,
\[
 \eta_x\longrightarrow\frac{\dd y}{\pi\sqrt{y(1-y)}} .
\]
These conclusions also hold for rank-one problems of dimension at
most \(m\), with \(\|u\|=1\), whose quasi-norms divided by \(\Cq(m)\)
tend to one in the finite window of
Theorem~\ref{t:dim} with finite \(z\). The three laws together
do not imply asymptotic optimality.
\end{thm}

\subsection{Several exponents on the same input}
A single triple \eqref{e:class} gives quasi-norms at many
exponents. Normalize its performance at \(\lambda q\) by
\begin{equation}\label{e:eff}
 E_q(\lambda)=\frac{\|Y\|_{\lambda q}}
            {r^{1/(\lambda q)}M_{\theta,\lambda q,r}(m)} .
\end{equation}
Allow \(m=\infty\), meaning all finite matrices without a
dimension limit. For a square root with \(m=\infty\), the best
common fraction for \(q\) and \(2q\) tends to \(0.973289\) to
six decimals. Requiring asymptotic optimality at \(q\) forces
the efficiency at \(2q\) to tend to \(0.907943\) to six
decimals. In the reverse direction there is a whole interval
of limiting efficiencies. A dimension bound can reduce this
interval to a point.

Set \(F_\infty=1,\ \varrho_\infty(y)=\ee^{-y}\) on \(y\ge0\),
and \(\mathfrak h_\infty=1\).
Let \(\Lambda\subset(0,\infty)\) be nonempty and compact.
For \(0<t\le\infty\) and a probability \(w\) on \(\Lambda\) put
\begin{align}
 f_{\lambda,t}(y)&=\lambda\varrho_{\lambda t}(\lambda y),\qquad
 g_{w,t}(y)=\int_\Lambda f_{\lambda,t}(y)\dd w(\lambda),\nonumber\\
 I_t(w)&=\int_\Lambda D(f_{\lambda,t}\Vert g_{w,t})\dd w(\lambda),
 \qquad D(f\Vert g)=\int f\log(f/g).\label{e:profiles}
\end{align}
Thus \(D(f\Vert g)\) is relative entropy. At \(t=0\) use
\(f_{\lambda,0}(y)=2(1-y)_+\) on \(y\ge0\) for every
\(\lambda\), and \(I_0(w)=0\). This common density is the
limit of \(t f_{\lambda,t}(ty)\).

\begin{thm}[Simultaneous efficiencies]\label{t:rates}
Fix \(0<\theta<1\). Suppose \(q\downarrow0\) and
\(t_m\to T\in[0,\infty]\), allowing \(r,m\) to vary and
using \(t_\infty=\infty\). At \(T=0\) assume \(m/r\to\infty\). For each continuous positive
target \(\eta\) on \(\Lambda\),
\begin{align}
 \sup\ \inf_{\lambda\in\Lambda}
        \frac{E_q(\lambda)}{\eta(\lambda)}
 &\longrightarrow
 \exp\left(-\max_w\left\{\int_\Lambda\log\eta\dd w
                                   +\theta I_T(w)\right\}\right),
 \label{e:cap}\\
 \sup\exp\!\int_\Lambda
              \log E_q(\lambda)\dd w(\lambda)
 &\longrightarrow \exp(-\theta I_T(w))
                \qquad\text{for each fixed }w .
 \label{e:geom}
\end{align}
The suprema are over \eqref{e:class} with the shorter dimension
at most \(m\). In both formulas \(r\) real positive rank-one updates in
direct sum suffice asymptotically.

Fix \(w\) and consider all sequences of inputs attaining the
limit in \eqref{e:geom}. For each \(\nu>0\), put
\(e_\nu=\exp(-\theta D(f_{\nu,T}\Vert g_{w,T}))\).
The set of possible limits of \(E_q(\nu)\) is exactly
\begin{equation}\label{e:alllimits}
 \begin{cases}
 \{e_\nu\},& T<\infty\ \text{or}\ w((0,\nu])>0,\\
 [0,e_\nu],& T=\infty\ \text{and}\ w((0,\nu])=0 .
 \end{cases}
\end{equation}
In the first case every such sequence converges at \(\nu\).
At \(T=0\) it converges to 1 uniformly on each compact
interval of positive rates. All assertions hold also when
one keeps the first \(m\) singular values in unrestricted
dimension, using the prefix supremum as denominator in
\eqref{e:eff} with the same factor \(r^{1/(\lambda q)}\).
\end{thm}

For \(T=\infty\) and \(w\) concentrated at 1, the condition
is \(E_q(1)\to1\) and the upper endpoint is
\begin{equation}\label{e:transfer}
 e_\nu=\exp\big(\theta(1-1/\nu-\log\nu)\big).
\end{equation}
The second line of \eqref{e:alllimits} then applies precisely
when \(\nu<1\). With a continuous distribution of rates it
can also apply at the smallest point of the support.

For \(\eta=1\), the maximum in \eqref{e:cap} divided by
\(\theta\) is the information capacity of the family in
\eqref{e:profiles}. The identity between capacity and information
radius is classical \cite{haussler,nak}. Here the family
arises from the positive spectral half-line after rescaling.
The converse in \eqref{e:alllimits} will use a signed difference
of two resolvent integrals with a common cutoff.

\subsection{Background and proof strategy}
Krylov projection methods for low-rank updates are developed
in \cite{bcks,bks}. Displacement structure yields bounds on
singular values \cite{bt}, including estimates for square-root
updates with spectral information \cite{sda}. For compact
spectral intervals and a rank constraint, the optimum at one
position for operator monotone functions is related to best
rational approximation \cite{h67}. In the normalization
\eqref{e:class}, \cite[Theorem~1.1]{h69} gives the order of
the individual errors for fixed \(\theta\), uniformly in \(r\).
For square roots, \cite[Proposition~2.1]{h68} gives the exact
cost of prescribing a finite set of distinct output eigenvalues
of a positive rank-one update. Prescribing \emph{lower bounds}
allows all the output eigenvalues to move. Theorem~\ref{t:price}
describes this freedom at all powers. The comparisons with separate optimization in
Corollaries~\ref{c:gap} and \ref{c:det} use the sharp individual
estimates of \cite{h68,h70,h73}. Example~\ref{x:cost} uses the inverse
formula of \cite{h68} as an independent numerical check.

At output exponent \(q=1\), weak majorization for powers
\cite[Theorem~1.1]{laz} and for operator monotone functions
\cite[Theorem~1.1]{h56} gives the trace norm bound with constant one.
Ricard \cite[Theorem~3.2]{ric} proved the H\"older estimate for
fractional powers on noncommutative \(L_p\) spaces, including
\(p<1\). See also \cite{hsz} for operator H\"older functions.
In \eqref{e:holder} the input exponent is \(p=\theta q\).
The asymptotic question here concerns the best constant as
the \emph{output} exponent tends to zero. Two related problems
are the limit \(\theta\to0\) at fixed output exponent \cite{small}
and the norm of a divided difference near \(\theta=1\)
\cite{mult}. We give all the estimates we need from those
methods.

We first factor the resolvent integral for a positive update.
A Fourier inversion with two imaginary translations gives
simultaneous lower bounds. In the reverse direction, averaging
localized Fourier tests extracts a summable allocation from any
matrix. The allocation proves Theorem~\ref{t:price}, with special
care near \(\theta=1\).

For the exact equivalent a bounded factor in a singular value
estimate would persist in the answer. We use an analytic factor
of a determinant and opposite phases for the two halves of the
frequency line. The tests leave a positive remainder. We compute
its diagonal to retain the first correction in the power sum.
A common compression of all input directions gives the dimension
bound. A cut in the resolvent integral selects the optimal mass distribution for each dimension. We match the bound by quadrature and analytic interpolation with a varying step in the
logarithmic variable. Tapered node distributions and contour
estimates in rational approximation are discussed in \cite{tnw}.
Here the quadrature approximates an operator and its weights
also determine the resolvent denominator.

\section{Reduction to positive updates}\label{s:reduction}

\subsection{Trace inequalities}
We recall the two inequalities used below. For \(0<q\le1\),
\begin{equation}\label{e:traceineq}
 \|F+G\|_q^q\le\|F\|_q^q+\|G\|_q^q,\qquad
 \|FG\|_q\le\|F\|_{2q}\|G\|_{2q}.
\end{equation}
Indeed \(\sum_j\min(s_j(F),t)\) is the least value of
\(\|F_0\|_1+t\rank F_1\) over \(F=F_0+F_1\), by singular value
truncation and interlacing. Thus it is subadditive. For \(q<1\)
integrate against \(q(1-q)t^{q-2}\dd t\). The second inequality
follows by taking norms of exterior powers, so the products of
initial singular values of \(FG\) are bounded by the corresponding
products for \(F\) and \(G\). Weak majorization of logarithms,
the increasing convex function \(\exp(qx)\) and Cauchy--Schwarz
give the result. For the majorization step, a bound on every
prefix sum implies the same bound on sums of \((x-t)_+\)
by maximizing over the prefix length. Integrate in \(t\).
Zeros follow by limits. These arguments apply first to finite
sums and then to compact operators.

For \(0<\theta<1\) the formula
\[
 y^\theta=\cl\int_0^\infty\frac y{y+t}t^{\theta-1}\dd t
\]
gives operator monotonicity. If \(A-B=H_+-H_-\) is the Jordan
decomposition, compare both powers to that of
\(A+H_-=B+H_+\). Telescoping along the eigenvectors of
\(H_+\) and \(H_-\), scaling each step and using
\eqref{e:traceineq} proves \eqref{e:holder}. The rank-one
test gives the reverse bound for the constant. Its finiteness
follows from Theorem~\ref{t:price}. In particular
\begin{equation}\label{e:equal}
 \sup_{\eqref{e:class},\,X=I}r^{-1/q}\|Y\|_q=\Cq
\end{equation}
by taking \(r\) copies and using \(\tr |D|^{\theta q}\le r\).

\subsection{A single compression}
We keep the factors in the Cayley reduction of
\cite[Lemma~2.2]{h69}. Put
\[
 M=A\oplus B,\quad J=\begin{pmatrix}0&X\\-X^*&0\end{pmatrix},
 \quad U=(I+J)(I-J)^{-1},\quad N=UMU^*,\quad L_c=(I-J)/\sqrt2 .
\]
Here \(U\) is unitary, \(\|L_c\|\le1\) and
\(\|C_c\|\le\sqrt2\) for \(C_c=L_c^{-1}\). Direct multiplication
gives
\begin{equation}\label{e:cayley}
 L_c(f(M)-f(N))L_c^*=[f(M),J]
  =\begin{pmatrix}0&f(A)X-Xf(B)\\
                   (f(A)X-Xf(B))^*&0\end{pmatrix}
\end{equation}
for real \(f\). Write \(\Delta=[M,J]\). Its positive part has
rank at most \(r\) and norm at most one. For the estimate
\eqref{e:target} we use
\[
 M\le N+C_c\Delta_+C_c^* .
\]
The positive eigenvalues in \eqref{e:cayley} for \(f(y)=y^\theta\)
are the nonzero singular values of \(Y\). Monotonicity and the
minimax principle therefore bound them simultaneously by
\(2^\theta\) times the eigenvalues of one positive power
difference
\begin{equation}\label{e:positive}
 (B+VV^*)^\theta-B^\theta,\qquad
 \|V\|\le1,\quad V:\C^r\to\mathcal H ,
\end{equation}
using \(B=N/2\), \(VV^*=C_c\Delta_+C_c^*/2\).

For the exact constant we factor \(\Delta_+=\sum_{i=1}^r w_iw_i^*\)
along eigenvectors with zero columns allowed. Set
\[
 u_i=C_cw_i,\qquad B_i=N+\sum_{j<i}u_ju_j^*,\qquad
 Z_i=(B_i+u_iu_i^*)^\theta-B_i^\theta .
\]
Let \(Q\) be the adjoint of the isometric inclusion of the
strictly positive spectral subspace of \([M^\theta,J]\).
Then
\begin{equation}\label{e:common}
 0\le Q[M^\theta,J]Q^*\le
       \sum_{i=1}^r QL_c Z_iL_c^*Q^*,\qquad
 \dim\rang Q\le\min(\dim A,\dim B).
\end{equation}
The left side has power sum \(\|Y\|_q^q\). We will use
\begin{equation}\label{e:comm}
 \|u_i\|^2\le2,\qquad \|L_cu_i\|^2\le1,\qquad
 \|[L_c,B_i]\|\le5 .
\end{equation}
For the last inequality \(L_c\) commutes with \(U\),
\(\|[L_c,M]\|\le1\) and \(\|B_i-N\|\le2\).
There is no interchange of a positive part and a congruence
in these formulas.

\subsection{The integral operator}
In \eqref{e:positive} put
\[
 G_0(x)=\big(I+V^*(B+\ee^x)^{-1}V\big)^{-1}=H(x)H(x)^* .
\]
For any measurable square factor \(H\), the resolvent
identity gives
\begin{equation}\label{e:T}
 (B+VV^*)^\theta-B^\theta=\cl TT^*,\quad
 Tf=\int_\R \ee^{(1+\theta)x/2}(B+\ee^x)^{-1}VH(x)f(x)\dd x .
\end{equation}
Indeed the resolvent difference at \(t=\ee^x\) is
\((B+t)^{-1}VG_0(x)V^*(B+t)^{-1}\).
For a single vector \(u\), use its spectral measure in logarithmic
coordinates, denoted by \(\nu\), and set
\begin{equation}\label{e:G}
 G(x)=1+\ip{(B+\ee^x)^{-1}u}{u},\qquad H(x)=G(x)^{-1/2}.
\end{equation}
We use this convention also for \(\|u\|^2\le2\). The square
of the norm of the vector kernel of \(T\) at \(x\) is bounded by
\(\min(\ee^{\theta x},\|u\|^2\ee^{-\beta x})\). In fact
\(t(B+t)^{-2}\le(B+t)^{-1}\). A mass at \(B=0\) is understood
as a point at \(-\infty\).

For a unit vector, the squared kernel norm is exactly
\(-\ee^{\theta x}(\log G)'(x)\). Integration by parts,
using \(G(x)\le1+\ee^{-x}\), gives
\[
 \tr((B+uu^*)^\theta-B^\theta)
 =\cl\theta\int_\R\ee^{\theta x}\log G(x)\dd x\le1 .
\]
The upper integral is evaluated by \(B=0\). By scaling and
telescoping, \eqref{e:positive} has trace at most \(r\) and
operator norm at most 1, the latter from \(B+VV^*\le B+I\).

\subsection{Domains and approximation}\label{s:domain}
Under the domain assumption in Theorem~\ref{t:price},
\(X^*\Dom A\subset\Dom B\) follows by taking adjoints of the
defect relation on \(\Dom B\). In particular \(J\) preserves
\(\Dom M\) and is bounded there in the graph norm. The unitary
group \(\ee^{tJ}\) preserves this domain and
\(\|[M,\ee^{tJ}]\|\le |t|\|\Delta\|\) by integration. The
Laplace formulas for \((I\pm J)^{-1}\) thus converge on the
graph domain. Hence \(N\) has domain \(\Dom M\).

The compact extension of \(Y\) is given by the norm-convergent
integral
\begin{equation}\label{e:defect}
 \cl\int_0^\infty t^\theta(A+t)^{-1}D(B+t)^{-1}\dd t .
\end{equation}
It agrees with the difference on \(\Dom B\). The integrand
without \(\cl\) has norm at most
\(\min(2t^{\theta-1},t^{\theta-2})\) by the two resolvent
formulas. Truncating vectors spectrally and using closedness
of \(A^\theta\) gives the identity on \(\Dom B^\theta\).
Formula \eqref{e:cayley} for differences now follows on a core.
For positive comparisons one can first truncate the scalar
integral for \(y^\theta\) and then pass to the limit in the
differences.

For \eqref{e:positive} approximate \(B\) spectrally by operators
with finite spectrum, truncating at increasing heights.
The resolvents converge strongly at positive arguments, also
after the addition of \(VV^*\) by the resolvent identity in
\eqref{e:T}. Multiplication by finite-rank factors and dominated
convergence in \eqref{e:defect} give norm convergence of the
power differences. For each approximation the spectral
projections applied to the columns of \(V\) span a finite
reducing subspace, and the difference vanishes on its orthogonal
complement. Thus finite estimates of individual singular values
pass to the limit, as do finite sums and maxima. Supremizing
over finite prefixes gives \eqref{e:price}. In the converse
direction all positive lower targets in a finite list may be
retained with a loss of a factor two. The real approximations
preserve real data.

\section{A single update realizing the targets}\label{s:simlower}

For a compact operator write \(n(\lambda;F)=\#\{k:s_k(F)>\lambda\}\).
The Fourier transform is \(\widehat f(\xi)=\int\ee^{-i\xi t}f(t)\dd t\).
A normalized Gaussian \(g_J(t)=\pi^{-1/4}J^{-1/2}
\ee^{-t^2/(2J^2)}\) gives unit vectors
\(g_{x,\xi}(t)=g_J(t-x)\ee^{i\xi t}\). Plancherel gives
\begin{equation}\label{e:frame}
 \int_{\R^2}|\ip{f}{g_{x,\xi}}|^2\dm=\|f\|^2.
\end{equation}
In estimates \(c,C\) denote positive absolute constants that
can change from line to line. Dependence on fixed parameters
will be indicated.

\subsection{Inverting a weighted convolution}
Realize \(B\) as multiplication by \(\ee^v\) and use a unit
vector whose spectral measure in \(v\) has density \(\rho(v)\)
and possibly additional atoms. On the continuous output space
with Lebesgue measure, \eqref{e:T} has kernel
\begin{equation}\label{e:kernel}
 T(v,x)=\frac{\sqrt{\rho(v)}\,\ee^{(1+\theta)x/2}}
                  {(\ee^v+\ee^x)\sqrt{G(x)}}.
\end{equation}
Here \(G\) uses the full measure. We use \(T\) also for this
output restriction. Its singular values are bounded by those
before restriction. Define \(k_d(t)=\ee^{-dt/2}/(2\cosh(t/2))\).
With \(d=(1+\theta)/2\),
\begin{equation}\label{e:K}
 T=W_1\,(k_d*\,)\,W_2,\qquad W_1(v)=\sqrt{\rho(v)}\ee^{-\beta v/4},
 \qquad W_2(x)=\ee^{-\beta x/4}/\sqrt{G(x)} .
\end{equation}
The notation means multiplication on the two sides of convolution.

\begin{lem}\label{l:inv}
Suppose that the convolution in \eqref{e:K} has parameter
\(-1<d<1\), that \(T\) is compact, and that \(W_1,W_2\)
are positive bounded weights, each comparable
to a weight with Lipschitz logarithm. With a constant \(C\)
depending only on the two comparison factors and Lipschitz
bounds, uniformly in \(d\),
\[
 n(\ee^{-s};TT^*)\ge
 \frac{1}{2\pi^2}\int_\R
       \big(s+2\log(W_1(v)W_2(v))-C\big)_+\dd v .
\]
\end{lem}
\begin{proof}
For either weight take the Lipschitz comparison logarithm
\(\ell\), convolve it with a fixed normalized Gaussian and
subtract a constant. Exponentiating gives a comparable smaller
weight \(w\). Its reciprocal is entire and
\[
 |w(t+iy)^{-1}|\le Cw(t)^{-1}\qquad (|y|\le\pi).
\]
Indeed one can subtract \(\ell(t)\) inside the translated
Gaussian convolution and estimate the difference by its first
absolute moment times the Lipschitz bound. Replacing both
weights this way gives an operator \(T_0\) obtained by left and
right contractions. Denote the smaller weights by \(\widetilde W_1,\widetilde W_2\).

The beta integral gives
\(\widehat k_d(\xi)=\pi/\cosh(\pi(\xi-id/2))\). Take \(J=1\)
in \eqref{e:frame} and \(f=\widetilde W_1^{-1}g_{v,\xi}\). Define
\[
 h(t)=\frac{\ee^{-i\pi d/2}f(t-i\pi)
          +\ee^{i\pi d/2}f(t+i\pi)}{2\pi \widetilde W_2(t)}.
\]
Fourier transformation gives \(T_0h=g_{v,\xi}\). The Gaussian
decay justifies both translations, since the log weights grow
at most linearly. Also
\[
 \|h\|^2\le C\frac{\ee^{2\pi|\xi|}}{(W_1(v)W_2(v))^2}.
\]
For the spectral projection \(P\) of \(T_0T_0^*\) on
\((\ee^{-s},\infty)\),
\(\|(I-P)g_{v,\xi}\|^2\le\ee^{-s}\|h\|^2\).
Integrating the lower bound on \(\|Pg_{v,\xi}\|^2\) gives
the assertion since
\[
 \int_\R (1-\ee^{2\pi|\xi|-y})_+\fm
 =\frac{y_+-1+\ee^{-y_+}}{2\pi^2}
 \ge\frac{(y-1)_+}{2\pi^2}.
 \qedhere
\]
\end{proof}

\subsection{The continuous part}
Assume \(P(d)\le1\) in \eqref{e:price}. Use
\(a_j=\max_{n\in I_j}(b_n/h_n)^{1/\theta}\). First work with
one copy. Before normalization, take the density
\begin{equation}\label{e:dense}
 m(v)=
 \begin{cases}
 \ee^{v/2},&v<0,\\[1mm]
 \displaystyle\frac13\left(\ee^{-v}+\beta\ee^{-\beta v}
       +\sum_{j\ge0}a_j\frac{\beta}{2^j}
                     \ee^{-\beta v/2^j}\right),&v\ge0 .
 \end{cases}
\end{equation}
For \(\theta\le1/2\) replace \(b_i\) on \(I_*\) by its decreasing
majorant, still denoted by \(b_i\). Add a point of mass
\(\ee^{-10i}\) at \(-D_i\) for each \(i\in I_*\), where
\[
 D_0=0,\qquad D_i-D_{i-1}=100+b_i/\theta.
\]
Let \(D_*\) denote the largest \(D_i\), or zero when there
are no atoms. Then \(\theta D_*\le201\). The total mass \(Z\)
lies in \([2,4]\). Divide by \(Z\) and take the continuous
part of \(u\) to be \(\sqrt{m/Z}\), with atomic coordinates
\(\ee^{-5i}/\sqrt Z\).

For \(x\ge0\) one has \(1\le G(x)\le2\). For \(x\le-2D_*\)
one has \(G(x)\asymp\ee^{-x/2}\). Indeed the negative
continuous part gives this order by scaling, and the atoms
contribute at most \(\ee^{D_*}\). The logarithm of \(G\) is
1-Lipschitz everywhere. The logarithm of \(m\) has the same
bound separately on each side and its jump is bounded by
\(\log3\). Thus Lemma~\ref{l:inv} applies to \(\rho=m/Z\),
with absolute constants. For boundedness of \(W_2\) use
\(G(x)\gtrsim\ee^{-x/2}\) throughout \(x\le0\).

Fix \(R=2^j\) and suppose
\(a_j>0\). Put \(d_j=\log(R/(\beta a_j))\). In the integral
of Lemma~\ref{l:inv} use only \(v\le-2D_*\) and \(v\ge0\).
On the first interval \((W_1W_2)^2\gtrsim\ee^{\theta v}\). On the second the \(j\)th summand gives
\((W_1W_2)^2\gtrsim\ee^{-d_j-\beta(1+1/R)v}\). Consequently
\begin{align}
 n(\ee^{-s};TT^*)&\ge\frac{1}{4\pi^2}
   \left(\frac{(s-C)_+^2}{\theta}
    +\frac{(s-C-d_j)_+^2}{\beta(1+1/R)}\right)\nonumber\\
 &\ge\frac{(s-C-\theta d_j)_+^2}
                {4\pi^2\theta\beta(1+1/R)}.\label{e:two}
\end{align}
The second bound follows by convexity after increasing the
first denominator by the factor \(1+1/R\).
For \(n\in I_j\) take
\(s=2\pi R_n+\theta d_j+C+2\pi\).
Since \(R_n<2R\), the right side is at least \(n\).
Multiplying the squared singular values by \(\cl\) gives
the required \(c h_n a_j^\theta\) at every such position.

\subsection{The initial segment}
For \(\theta>1/2\) restrict \(v,x\) to \([0,H]\) with
\(H=50/\beta\). In \eqref{e:kernel} the factor \(\sqrt{\rho(v)}\)
is bounded below by \(c\sqrt{\beta}\) and
\(\ee^{-\beta x/2}/\sqrt{G(x)}\) by \(c\). The intervening
kernel is \(1/(1+\ee^{v-x})\). It differs from
\(\id_{x>v}\) in operator norm by at most \(2\log2\), by the
integral of the absolute difference on the line. The latter
triangular kernel has singular values \(H/(\pi(n-1/2))\),
by using the sine and cosine bases with
half-integer frequencies. For \(n\in I_*\) these singular
values exceed \(50\theta/\pi\). Thus
\(\cl s_n(T)^2\gtrsim\cl\beta H^2/n^2\gtrsim n^{-2}\).

For \(\theta\le1/2\) use the atomic rows of the full operator
in \eqref{e:T}. At \(x=-y\) with
\[
 y\in J_i=[D_{i-1}+30,D_i-30],
\]
the \(i\)th row \(t_i(x)\) satisfies
\begin{equation}\label{e:atoms}
 |t_i(-y)|^2\gtrsim\ee^{-\theta y},\qquad
 |t_k(-y)/t_i(-y)|\le2\ee^{-5|k-i|}\quad(k\ne i).
\end{equation}
In fact \(ZG(-y)\) is at most
\[
 5+\pi\ee^{y/2}
 +\sum_k\frac{\ee^{-10k}}{\ee^{-D_k}+\ee^{-y}}
 \le C\ee^{y-10i}.
\]
For \(k<i\), \(y-D_k\ge30+100(i-1-k)\), and the later
masses decrease geometrically. The same comparison with
square roots of the masses gives the second bound in
\eqref{e:atoms}.

Use as orthonormal inputs the restrictions of \(t_i\) to
\(-J_i\) divided by their norms. The resulting matrix on the
atomic rows is \( (I+E)\diag(\|t_i\|_{L^2(-J_i)})\).
Both the row and column sums of \(|E_{ki}|\) are bounded by
\(4\sum_{j\ge1}\ee^{-5j}<1/2\). Finally
\[
 \cl\int_{J_i}|t_i(-y)|^2\dd y
      \gtrsim \theta \ee^{-\theta D_*}(40+b_i/\theta)
      \gtrsim b_i .
\]
The targets are decreasing, so minimax gives all the bounds
on \(I_*\). Taking \(r\) copies repeats each singular value
\(r\) times. Section~\ref{s:domain} supplies finite matrices
for finite lists.

\section{Counting from localized tests}\label{s:packets}

\subsection{A logarithmic integral}
For \(R=2^j\) let \(m\ge0\) on the positive half-line have
integral at most an absolute constant, with
\(m(x)\ge\beta/(1+\beta x)^2\). Put
\begin{equation}\label{e:allocation}
 B_j=R^{-2}+\int_0^{30R/\beta}
               \frac{\beta x}{30R}m(x)\dd x .
\end{equation}
Then \(\sum_{j\ge0}B_j\le C\), since the weights at any
fixed \(x\) sum to at most two.

\begin{lem}\label{l:count}
Let \(W=s+\log\beta\) and \(R\le W\le20R\). Then
\begin{align}
 &\int_{x\ge0,\ \xi\in\R}
    \min\{1,\ee^{s-\beta x-2\pi|\xi|}m(x)\}\dm
 \nonumber\\[-1mm]
 &\hspace{13mm}\le
 \frac{W^2-2W\log(R/B_j)}{4\pi^2\beta}+C R/\beta .
 \label{e:phasebound}
\end{align}
If \(\beta\ge1/R\), the same bound holds with
\(m(x)+\ee^{-2\pi|\xi|}\) in the integrand and unchanged \(B_j\).
\end{lem}
\begin{proof}
Beyond \(l=W/\beta\) integrate the exponentials directly.
The two costs are \(O(1/\beta)\) and \(O(1/\beta^2)\),
the latter only in the second assertion. On \([0,l]\) put
\(u=W-\beta x+\log(m(x)/\beta)\). Integrating in frequency
gives \((u_++\min(1,\ee^u))/(2\pi^2)\).
The floor on \(m\) gives \(u\ge W-\beta x-2\log(1+W)\).
Thus replacing \(u_+\) by \(u\) costs at most
\(C\log^2(1+W)/\beta\). Jensen's inequality gives
\[
 \frac1l\int_0^l\log(m(x)/\beta)\dd x
 \le \log\left(\frac1l\int_0^l xm(x)\dd x\right)
           +1-\log(\beta l)\le\log(CB_j/R).
\]
These estimates prove \eqref{e:phasebound}. With the additional
exponential, the frequency integral is bounded by
\[
 \frac1{2\pi^2}
 \big(\max\{0,u,(s-\beta x)/2\}+C\big),
\]
by integrating both tails past the indicated maximum in
\(2\pi|\xi|\). Since \(s-W\le\log R\), the new term can
increase the maximum only within \(C\log(2+R)/\beta\)
of \(l\), by at most \(C\log(2+R)\).
\end{proof}

\subsection{Transport of the matrix factor}
Work in finite dimension in \eqref{e:positive}. We first
bound the spectrum in terms of a single integrable function
independent of \(j\). Put
\(\mu(S)=r^{-1}\tr(V^*E_B(S)V)\), a measure of mass at most 1.
Use \(\|Z\|_{\mathrm{av}}^2=r^{-1}\tr Z^*Z\) for operators
with \(r\) columns.

\begin{lem}\label{l:packet}
For a suitable factor \(H\) in \eqref{e:T} there is an entire
matrix function \(F\) such that, with \(T_F\) defined by
substituting \(F\) for \(H\),
\[
 TT^*\le4 T_F T_F^* .
\]
For \(J=1\), \(Z_{x,\xi}h=T_F(g_{x,\xi}h)\), \(h\in\C^r\),
one has
\begin{equation}\label{e:packet}
 \|Z_{x,\xi}\|_{\mathrm{av}}^2\le C\ee^{-2\pi|\xi|}
 \begin{cases}
   \ee^{\theta x},& x<0,\\
   \ee^{-\beta x}\big(m(x)+\ee^{-2\pi|\xi|}\big),& x\ge0 ,
 \end{cases}
\end{equation}
where \(m\) satisfies the hypotheses of Lemma~\ref{l:count}.
\end{lem}
\begin{proof}
One has \(0\le G_0'\le G_0\), by differentiating the inverse.
Solve
\[
 H'=\tfrac12G_0'G_0^{-1}H,\qquad H(0)=G_0(0)^{1/2}.
\]
The differential equation for \(HH^*\) gives \(HH^*=G_0\)
by uniqueness. Hence \(\|H^{-1}H'\|\le1/2\).
It follows that
\(\|H(x)^{-1}H(t)-I\|\le\ee^{|x-t|/2}-1\).
Convolve \(H\) with a normalized Gaussian of sufficiently
small absolute width to get \(F\). Then
\[
 \|H(x)^{-1}F(x)-I\|\le1/2,\qquad
 \|H(x)^{-1}F(x+iy)\|\le C\quad (|y|\le2\pi).
\]
Consequently \(G_0(x)\le4F(x)F(x)^*\), which gives the claimed
operator inequality. This choice of factor avoids differentiating
a noncommuting matrix square root.

Translate the integral defining \(Z_{x,\xi}\) by
\(2\pi i\sign\xi\), choosing either side at zero. On the new
line the resolvent is unchanged. With \(t\) the real part of
the integration variable, the squared averaged norm of
\(\ee^{(1+\theta)t/2}(B+\ee^t)^{-1}VH(t)\) is at most
\(\min(\ee^{\theta t},\ee^{-\beta t})\). The first bound
uses \(H^*V^*(B+\ee^t)^{-1}VH\le I\).
The Gaussian and the bound on \(F\) give a squared norm for
the translated integral of at most
\(C\min(\ee^{\theta x},\ee^{-\beta x})\ee^{-4\pi|\xi|}\).

Each distinct eigenvalue \(b>0\) gives a pole at
\(v+i\pi\sign\xi,\ v=\log b\). Zero gives none.
The ranges of the corresponding projections \(E_b\) are
orthogonal. After removal of a factor \(C\ee^{-2\pi|\xi|}\), the squared
averaged norm of the sum of residues is bounded by
\[
 \sum_{b>0}\ee^{-\beta v-(v-x)^2}
       \|E_bVF(v+i\pi\sign\xi)\|_{\mathrm{av}}^2 .
\]
For \(x\ge0\) use \(\|F\|\le C\) on the strip and take
\[
 m(x)=\frac{\beta}{(1+\beta x)^2}
             +\int_{b>0}\ee^{-(\log b-x)^2/2}\dd\mu(b).
\]
For \(x<0\) factor \(H(x)\) to the left of the relative
matrix \(H(x)^{-1}F(v+i\pi\sign\xi)\), whose norm is at most
\(C\ee^{|v-x|/2}\). The scalar coefficient including this
squared loss is bounded by \(C\ee^{\theta x}/(b+\ee^x)\).
Summing uses the same bound on
\(H^*V^*(B+\ee^x)^{-1}VH\) as before.
\end{proof}

\subsection{Counting with both tails}
For a positive operator \(K\) on \(L^2(\R,\C^r)\), apply
\eqref{e:frame} in each direction and use concavity of
\(y\mapsto\min(1,\ee^s y)\). With
\(Z_{x,\xi}h=K^{1/2}(g_{x,\xi}h)\) this gives
\begin{equation}\label{e:uppercount}
 \frac{n(\ee^{-s};K)}r
 \le\frac{\tr\min(I,\ee^s K)}r
 \le\int_{\R^2}\min(1,\ee^s\|Z_{x,\xi}\|_{\mathrm{av}}^2)\dm .
\end{equation}
Here \(\min(I,\ee^s K)\) denotes spectral calculus. Apply
this to \(T_F^*T_F\), whose packet norms agree with those of
Lemma~\ref{l:packet}. Fixed multiplicative constants in
thresholds correspond to bounded translations of \(s\).
Assume for the rest of this section that \(\beta\ge1/R\).
The integral for \(x<0\) in \eqref{e:packet} is at most
\(s^2/(4\pi^2\theta)+O((s+1)/\theta)\) for \(s\ge1\).
Lemma~\ref{l:count} gives the positive part. Writing
\(d_j=\log(R/(\beta B_j))\), we obtain for
\(2R\le s\le16R\) and sufficiently large \(R\)
\begin{equation}\label{e:mod}
 \frac{n(\ee^{-s};TT^*)}r
   \le\frac{(s-\theta d_j)^2}{4\pi^2\theta\beta}
                  +C R/(\theta\beta).
\end{equation}
Indeed \(|\log\beta|\le\log R\) and
\(R^{-2}\le B_j\le C\), so all omitted quadratic logarithms
cost \(O(R/\beta)\).
For \(n\in I_j\) set \(s=2\pi R_n+\theta d_j-C_0\).
Taking \(C_0\) large and then \(R\) sufficiently large forces
the right side below \(n-1\). This proves \eqref{e:target}
on these blocks, upon using \eqref{e:T} and normalizing
the summable \(B_j\) by an absolute constant.

\section{The endpoint near the identity}\label{s:end}

For \(\beta\) small, the estimate with a second exponential
in Lemma~\ref{l:count} can cost too much. We decompose the
integral and treat low frequencies separately.

\subsection{Two elementary estimates}
Suppose \(\theta\ge1/2\). Denote the part of \eqref{e:defect}
with \(0<t<1\) by \(Y_0\). Uniformly in \eqref{e:class},
\begin{equation}\label{e:dyadic}
 s_{rm^2+1}(Y_0)\le C\cl\ee^{-cm},\qquad m=0,1,\ldots .
\end{equation}
In the scalar formula for the power, discard \(t<2^{-m}\).
On each of the remaining \(m\) dyadic intervals \([h,2h]\),
expand \(y/(y+t)\) about \(t=3h/2\) through degree \(m-1\)
in \(t\). The error is at most \(3^{-m}\) by the geometric
remainder. After integration the error in the difference is
bounded by \(C\cl(2^{-m/2}+3^{-m})\).
Each interval gives a polynomial of degree
at most \(m\) in \((y+3h/2)^{-1}\). Its difference with \(X\)
has rank at most \(rm\), by telescoping the powers of the two
resolvents and using the resolvent defect of rank at most \(r\).

For the remaining part of \eqref{e:T} we may replace \(G_0\)
by \(I\) in the positive integral. For \(0<\tau\le1/2,\ t\ge1\)
one has \(t^\theta\le (1-\tau)^{-\theta}(t-\tau)^\theta\).
Translation and extension of the integral give the upper bound
\begin{equation}\label{e:der}
 (1-\tau)^{-\theta}\cl\int_0^\infty
      s^\theta(B+\tau+s)^{-1}VV^*(B+\tau+s)^{-1}\dd s .
\end{equation}
Write \(x=\log(1+b/\tau)\ge0\) at a spectral value \(b\)
of \(B\). In this basis \eqref{e:der} is the entrywise
product of \(VV^*\) and the kernel
\begin{align}
 &(1-\tau)^{-\theta}\tau^{-\beta}\ee^{-\beta(x+y)/2}
                 K_\theta(x-y),\nonumber\\
 &K_\theta(v)=\frac{\sinh(\theta v/2)}{\sinh(v/2)},\qquad
 \sigma_\theta(\xi)=\widehat K_\theta(\xi)
       =\frac{2\pi\sin(\pi\beta)}{\cosh(2\pi\xi)-\cos(\pi\beta)}.
 \label{e:symbol}
\end{align}
Indeed the scalar integral is the divided difference of the
power. For the transform substitute \(u=\ee^v\) and integrate
\((u^{d_--1}-u^{d_+-1})/(1-u)\) with
\(d_\pm=(1\pm\theta)/2-i\xi\). Splitting at 1 and expanding
on \((0,1)\) after inversion on the other part gives
\(\pi(\cot(\pi d_-)-\cot(\pi d_+))\).

One has
\begin{equation}\label{e:lorentz}
 0\le\sigma_\theta(\xi)\le\frac{\beta}{\xi^2+\beta^2/4}.
\end{equation}
Use \(\cosh v\ge1+v^2/2\), \(\sin(\pi\beta)\le\pi\beta\)
and \((\pi\beta/2)\cot(\pi\beta/2)\le1\).
The upper multiplier is the transform of
\(\ee^{-\beta|v|/2}\), which gives, after weighting,
\(\min(\ee^{-\beta x},\ee^{-\beta y})\). This comparison
is in positive semidefinite order and persists under
entrywise multiplication by \(VV^*\).

Restrict the rows to \(x\ge x_0\ge0\). The latter comparison
matrix is the Gram matrix of
\(\id_{[0,\ee^{-\beta x}]}\otimes v_x\), with \(v_x\) the
column obtained by taking the adjoint of the corresponding
row of \(V\). Repeated spectral values are counted with their
individual rows. Project the scalar indicators onto functions
constant on \(l\) equal intervals of
\([0,\ee^{-\beta x_0}]\). The remaining Gram matrix has
trace at most \(r\ee^{-\beta x_0}/(4l)\), and the projection
uses at most \(rl\) directions. Thus at position \(2rl+1\)
the bound is \(\ee^{-\beta x_0}/(4l^2)\), before the prefactor
in \eqref{e:symbol}. Taking \(\tau=1/2,\ x_0=0\) and combining
with \eqref{e:dyadic} proves, for \eqref{e:positive},
\begin{equation}\label{e:poly}
 s_{r(n-1)+1}\le Cn^{-2}\qquad(\theta\ge1/2).
\end{equation}
For example one may take \(m=\lfloor\sqrt{n/4}\rfloor\)
and \(l=\lfloor n/4\rfloor\) for \(n\ge8\), using the
operator norm for the other terms.

\subsection{The range near one with many indices}
Take \(R=2^j\) sufficiently large and \(\beta<1/R\).
Use \(\tau=1/2\). We count at threshold \(\cl\ee^{-s}\),
where
\begin{equation}\label{e:cent}
 s=2\pi R_n+\theta\log(R/(\beta B_j))-C_0,\qquad n\in I_j .
\end{equation}
Here \(B_j\) will be given by \eqref{e:allocation} for the
high frequencies. In particular \(R^{-2}\le B_j\le C\).
Once \(C_0>0\) is fixed and \(R\) sufficiently large,
\(W=s+\log\beta\in[2R,16R]\).
We show that all contributions except the high frequencies
use at most \(CrR/\beta\) singular values, using fixed fractions
of the threshold. We use
\(n(t+u;F+G)\le n(t;F)+n(u;G)\), from singular value
truncation.

For \(Y_0\) use \eqref{e:dyadic} with \(m\le C(1+s)\)
chosen large enough. Here
\((1+s)^2\le C(R+|\log\beta|)^2\le CR/\beta\).
In \eqref{e:symbol} restrict first to \(|\xi|\le1\).
This is a Gram matrix, apart from a bounded prefactor, with
vectors
\[
 \ee^{-\beta x/2} v_x\otimes
   \big(\sigma_\theta(\xi)^{1/2}\ee^{ix\xi}\id_{|\xi|\le1}\big)
 \quad\text{in }\C^r\otimes L^2(\R,\dd\xi/(2\pi)).
\]
Split the rows at \(H=100R/\beta\). The full Gram matrix
is bounded by twice the direct sum of the two diagonal blocks.
In the first, approximate \(\ee^{ix\xi}\) by its Taylor
polynomial of degree \(\lceil10H\rceil\), with error
at most \(\ee^{-H}\) by the real-variable remainder.
Projection onto the corresponding weighted polynomial space
uses \(O(rH)\) directions. The residual Gram matrix has
trace at most \(Cr\ee^{-2H}\), since
\(\int\sigma_\theta(\xi)\fm=\theta\le1\).
At most \(r\) further directions reduce the error below a
fixed small fraction of \(\cl\ee^{-s}\).
For the other block use the indicator projection above with
\(x_0=H,\ l=\lceil R/\beta\rceil\). The bound
\(C\ee^{-100R}/l^2\) suffices since
\(\cl\asymp\beta\) and \(\ee^{-s}=\beta\ee^{-W}\).

On \(|\xi|\ge1\) the symbol is bounded by
\(C\cl/\cosh^2(\pi\xi)\). Extend this majorant to the line.
After removing \(C\cl\), use the covariance of the vectors
\(\ee^{-\beta x/2}v_x\otimes\ee^{ix\xi}/\cosh(\pi\xi)\).
Its nonzero eigenvalues equal those of their Gram matrix.
Test it by Gaussian packets in \(\xi\) with center \(w\)
and frequency \(v\), with normalization as in \eqref{e:frame}
after the constant change of measure. Translation by
\(3i\sign(x-v)/8\) gives
\[
 \left|\int_\R
 \frac{g_1(\xi-w)\ee^{i(x-v)\xi}}{\cosh(\pi\xi)}\dd\xi
 \right|^2\le C\ee^{-2\pi|w|-3|x-v|/4}.
\]
The averaged diagonal in \eqref{e:uppercount} is at most
\[
 C\ee^{-2\pi|w|}\begin{cases}
  \ee^{3v/4},&v<0,\\
  \ee^{-\beta v}m(v),&v\ge0,
 \end{cases}
 \quad
 m(v)=\frac{\beta}{(1+\beta v)^2}
       +r^{-1}\sum_x\|v_x\|^2\ee^{-|x-v|/4}.
\]
We used \(\beta\le1/2\). This \(m\) is common to all these
blocks and has bounded integral. For \(v<0\) the normalized
count costs \(O((1+s)^2)\). For \(v\ge0\) apply
Lemma~\ref{l:count} with no extra exponential. Bounded
translations of \(s\) cost \(O(R/\beta)\).
Including all contributions, the count divided by \(r\)
is at most
\[
  \frac{(W-\log(R/B_j))^2}{4\pi^2\beta}+C R/\beta .
\]
By \eqref{e:cent} the expression being squared equals
\(2\pi R_n-\beta\log(R/(\beta B_j))-C_0\).
It is positive for large \(R\). Choosing \(C_0\) large gives
a bound below \(n-1\). This proves \eqref{e:target} in the
remaining unbounded range of \(R\).

\subsection{Completing Theorem~\ref{t:price}}
When \(\theta\le1/2\) the trace and operator bounds from
Section~\ref{s:reduction} give
\(\sum_{n\ge1}s_{r(n-1)+1}\le2\) for the positive update,
by bounding each term after the first by the average of its
\(r\) predecessors. They give \(s_{r(n-1)+1}\le C/n\) as
well. For \(\theta>1/2\) use \eqref{e:poly}.
If \(1\le R_n\le C_1\) for any fixed absolute \(C_1\),
then \(h_n\) is comparable to \(\theta\) in the first case
and to \(\beta^2\) in the second. Indeed
\(\beta^{-\beta}\) is bounded. Hence a fixed finite number
of initial blocks can be included by adding unit weights
for them. Combine the two sequences \eqref{e:allocation}
and these finite weights, and normalize their sum.
The compression in Section~\ref{s:reduction} costs at most
two. This proves the upper bound. Section~\ref{s:simlower}
proved the converse.

\section{Lower bound with the exact constant}\label{s:exactlower}

In the rest of the paper \(q\downarrow0\). Use the parameters
\[
 a=\theta q,\quad b=\beta q,\quad d=\frac b{1-q},\quad
 V(x)=\ee^{\theta x-x_+},\quad
 S=\int_\R V(x)^q\dd x=\frac1a+\frac1b .
\]
Here \(x_\pm=\max(\pm x,0)\). For the power sums our target is
\begin{equation}\label{e:normal}
 \Nq=\frac{(4\pi^2\cl)^q}{2\pi^2 q}
       \left(\frac{\pi^{-q}}a+d^{q-1}\right).
\end{equation}
We will show that both \(\Cq^q\) and \(\Mq^q\) equal
\(\Nq(1+o(q))\) uniformly. In particular, an additive
\(o(S)\) inside a trace after removal of \(\cl^q\)
suffices when \(\beta\ge q^4\).

\subsection{A continuous test}
Suppose the spectral measure in \eqref{e:kernel} has positive
continuous density \(\rho\). Put \(k(t)=1/(2\cosh(t/2))\),
so \(\widehat k(\xi)=\pi/\cosh(\pi\xi)\). For \(0<q\le1/2\),
\begin{equation}\label{e:alt}
 \tr |T|^{2q}\ge
 \int_\R\left(\frac{\pi}{\cosh(\pi\xi)}\right)^{2q}\fm
 \int_\R\left(\frac{\rho(x)\ee^{-\beta x}}{G(x)}\right)^q\dd x .
\end{equation}
To see this, compress the input and output to a common compact
interval \(I\). The kernel is \(l(v)k(v-x)r(x)\) with
\(l(v)=\sqrt{\rho(v)}\ee^{-v/2}\),
\(r(x)=\ee^{\theta x/2}/\sqrt{G(x)}\). The compression is
similar to the positive operator \(D_0\Kk D_0\) on its support,
where \(D_0=\id_I\sqrt{lr}\) and \(\Kk\) is convolution by \(k\).
The singular values of the compression dominate its eigenvalues
in prefix products, by exterior powers. Hence
\[
 \tr|T|^{2q}\ge\tr(D_0\Kk D_0)^{2q}
             \ge\|\Kk^{q}D_0^{2q}\|_2^2 .
\]
The last inequality is the reverse Araki--Lieb--Thirring
inequality \cite{araki}. For completeness, for bounded positive
\(E,F\) and \(0<z<1\), the three-lines theorem applied to
\(E^w F^w\) gives \(\|E^zF^z\|\le\|EF\|^z\), by regularization.
Applying this to exterior powers and then using log majorization
as in Section~\ref{s:reduction} gives
\(\|E^zF^z\|_2^2\le\tr |EF|^{2z}\) when the products are
Hilbert--Schmidt. Take \(E=\Kk^{1/2},F=D_0,z=2q\).
Plancherel evaluates the final squared norm. Increasing \(I\)
to the line gives \eqref{e:alt}.

The frequency factor in \eqref{e:alt} equals
\begin{equation}\label{e:fourier}
 \frac{(4\pi^2)^q}{2\pi^2}
 \int_0^\infty\frac{\ee^{-qy}}{(1+\ee^{-y})^{2q}}\dd y
 =\frac{(4\pi^2)^q}{2\pi^2q}\big(1+O(q^2)\big),
\end{equation}
since the integral differs from \(1/q\) by \(O(q)\).

\subsection{One density for the two half-lines}
Fix \(0<\eps<1/(2\pi)\) and take \(q\) small enough that
\(d<1/4\). Use the probability density
\begin{equation}\label{e:rho}
 \rho(v)=\eps\frac{\ee^{v/2}}{1+\ee^v}
       +(1-\pi\eps)\frac{\sin(\pi d)}{\pi}
                     \frac{\ee^{(1-d)v}}{1+\ee^v}.
\end{equation}
The beta integral and partial fractions give, for \(t=\ee^x\),
\begin{equation}\label{e:Gc}
 G(x)=1+\frac{\pi\eps}{\sqrt t(1+\sqrt t)}
         +(1-\pi\eps)\frac{t^{-d}-1}{1-t},
\end{equation}
using the continuous value at 1. For \(x<0\) the last quotient
is at most \(\ee^{-dx}\), since \(t^d\ge t\). Thus
\(G(x)\asymp_\eps\ee^{x_-/2}\) on the line, and more precisely
\[
 \frac{\rho(x)\ee^{-\beta x}}{G(x)}
  \ \ge\ \frac{\ee^{\theta x}}{\pi}
              \exp(-C_\eps\ee^{x/4})\qquad(x<0).
\]
On \(x\ge0\) use \(G(x)\le1+\ee^{-x}\) and the second term
of the density. As \(\sin(\pi d)/(\pi d)=1+O(d^2)\) and
\(q(\beta+d)=d\), we obtain
\begin{equation}\label{e:continuous}
 \int_\R\left(\frac{\rho(x)\ee^{-\beta x}}{G(x)}\right)^q\dd x
 \ge \frac{\pi^{-q}}a
     +(1-\pi\eps)^q(1-O(qd^2))d^{q-1}-O_\eps(q).
\end{equation}
Indeed the losses from \(\ee^{x/4}\) on the left and
\(\log(1+\ee^{-x})\) on the right are integrable before the
factor \(q\). Since \(d^{q-1}\gtrsim q^{q-1}\), the last
absolute error is relatively \(O_\eps(q^2)\). By finite
approximation of any prefix, \eqref{e:alt}--\eqref{e:continuous}
imply
\begin{equation}\label{e:lowerconstant}
 \liminf_{q\downarrow0}\inf_{0<\theta<1}
     \frac{\Cq^q/\Nq-1}{q}\ge0 ,
\end{equation}
on letting \(\eps\downarrow0\). Direct sums give the same lower
bound for \(\Mq\).

\section{The two frequency half-lines}\label{s:frames}

We construct the packets needed for the upper bound. Throughout
the next two sections we may shift each \(B_i\) by the same
small positive scalar. Inequality \eqref{e:common} then applies
to the shifted matrices, and the estimates pass to the limit by
continuity. For one column suppress \(i\) and use
\(B>0,\ \|u\|^2\le2\), with \(G\) as in \eqref{e:G}.
The width \(J\ge1\) is fixed until the final limit.

\subsection{A determinant factor}
Let \(b_i\) and \(a_i\) be the increasingly ordered eigenvalues
of \(B\) and \(B+uu^*\), respectively. Put
\begin{equation}\label{e:factor}
 G(t)=\prod_i\frac{a_i+\ee^t}{b_i+\ee^t},\quad
 F(z)=\prod_i\frac{\sqrt{b_i}+\ee^{z/2}}{\sqrt{a_i}+\ee^{z/2}},
 \quad P(v)=\frac1{2\pi\cosh(v/2)} .
\end{equation}
The first identity is the determinant lemma. In \(|\im z|\le\pi\)
one has \(|F(z)|\le1\), and
\[
 |F(t\pm i\pi)|^2=G(t)^{-1},\qquad
 W(t):=-2\log F(t)=(P*\log G)(t).
\]
For the convolution identity, \(P\) is an even probability
density and
\[
 \int_\R P(t-y)\log(b+\ee^y)\dd y
              =2\log(\sqrt b+\ee^{t/2}).
\]
At \(b=0\) both sides equal \(t\). Differentiation for \(b>0\)
and the substitution \(s=\ee^{y/2}\) give the same derivative
on each side.

Write
\[
 A_\sigma(t)=\sqrt{G(t)}F(t-i\sigma\pi)
     =\ee^{i\sigma\phi(t)},\qquad \sigma=\pm1.
\]
The phase \(\phi\) can be chosen bounded by \(\pi/2\).
In fact the intervals \([\sqrt{b_i},\sqrt{a_i}]\) have
disjoint interiors by interlacing. For their union \(E\),
\[
 \log F(z)=-\int_E\frac{\dd s}{s+\ee^{z/2}}.
\]
At \(z=t-i\pi\) the absolute imaginary part is at most
\(\int_0^\infty y(s^2+y^2)^{-1}\dd s=\pi/2\), \(y=\ee^{t/2}\).
After differentiation every fixed positive order is bounded
on the strip by scaling \(s\) by \(y\). These bounds on the
derivatives of \(W,\phi\) are independent of the spectrum.

\subsection{Packets and the missing part}
Let
\begin{equation}\label{e:packet2}
 h_{x,\xi}(t)=A_\sigma(t)g_J(t-x)
       \ee^{i\xi t+i\sigma\kappa(x)(t-x)^2/2},\qquad
 2\pi\kappa(x)=
 \begin{cases}\theta,&x<0,\\-\beta,&x\ge0,\end{cases}
\end{equation}
where \(\sigma=\sign\xi\). At zero choose either sign.
The two different phases require a correction to
\eqref{e:frame}. Set \(p(s)=s^2/(1+s^2)\).

\begin{lem}\label{l:missing}
For \(L_0\) sufficiently large depending only on \(J\), put
\[
 S_0=\int_{\R^2}p(\xi/L_0)h_{x,\xi}h_{x,\xi}^*\dm,\qquad
 D_0=I-S_0,\qquad K_0=\int_\R(1-p(\xi/L_0))\fm=L_0/2.
\]
Then \(0\le D_0\le I\), and \(D_0\) has a continuous kernel
with
\begin{equation}\label{e:diag}
 D_0(t,t)=K_0+\frac1\pi\left(\phi'(t)
         +\int_\R\kappa(x)(t-x)g_J(t-x)^2\dd x\right).
\end{equation}
In particular
\(\int D_0(t,t)V(t)^q\dd t=K_0 S+O_J(1)\).
\end{lem}
\begin{proof}
The positive weak integral defining \(S_0\) is bounded by
\(2I\), by extending each frequency half-line separately to
the line and using Plancherel. Let \(a_\sigma(t,x)\) denote the
factor of \(h_{x,\xi}(t)\) left after removing \(\ee^{i\xi t}\).
Set \(M_\sigma(t,u)=\int a_\sigma(t,x)
\overline{a_\sigma(u,x)}\dd x\). It is 1 on the diagonal.
All derivatives in \(t,u\) through order three are bounded by
\(C_J\), by Cauchy--Schwarz and Gaussian moments. No derivative
of \(\kappa\) is used.

Make the unitary change of spatial variable \(y=L_0t\).
In these coordinates the difference of \(S_0\) and the
Fourier multiplier \(p\) has kernel
\begin{equation}\label{e:difference}
 \sum_{\sigma=\pm1}\Kk_\sigma(y-z)
        \big(M_\sigma(y/L_0,z/L_0)-1\big),
\end{equation}
where \(\Kk_\sigma\) is the inverse transform of
\(p(s)\id_{\sigma s>0}\). In distributions,
\[
 \Kk_\sigma(v)=\tfrac12\delta_0+
    \frac{i\sigma}{2\pi}\pv\frac1v-r_\sigma(v),\qquad
 r_\sigma(v)=\int_0^\infty\frac{\ee^{i\sigma sv}}{1+s^2}
                        \frac{\dd s}{2\pi}.
\]
These kernel identities follow by testing on smooth functions
of compact support, or first inserting Abel damping.

We give details of the estimate which ensures positivity.
The kernel \eqref{e:difference} and its derivatives of orders
\((1,0),(0,1),(1,1)\) all have Schur bounds \(C_J/L_0\).
Indeed, for \(|v|=|y-z|\le1\) the factor in parentheses
vanishes on the diagonal. Its quotient by \(v\) and the
indicated derivatives of that quotient are \(O_J(1/L_0)\),
by the integral difference quotient. This treats the principal
value and annihilates the delta. Also \(r_\sigma=O(1)\),
\(r_\sigma'=O(1+|\log|v||)\) off zero, by splitting the integral
at \(1/|v|\) and integrating the tail by parts. Its distributional
second derivative is \(r_\sigma-\delta_0/2-
(i\sigma/(2\pi))\pv(1/v)\). The product therefore has only
integrable bounds. For \(|v|\ge1\), \(\Kk_\sigma\) and its first
two derivatives are \(O(|v|^{-3})\), since the third distributional
derivative of \(s^j p(s)\id_{\sigma s>0}\) is a finite measure
for \(j=0,1,2\). Multiply these bounds by \(C_J|v|/L_0\)
for the undifferentiated parentheses and \(C_J/L_0\)
for their derivatives. This proves the Schur estimates.

If \(E_0\) denotes the operator in \eqref{e:difference}, the
four estimates give
\[
 |\ip{E_0 f}{f}|\le\frac{C_J}{L_0}
               \int_\R\frac{|\widehat f(s)|^2}{1+s^2}\frac{\dd s}{2\pi}.
\]
For example write \(f=f_0+\partial f_1\) with Fourier multipliers
\(1/(1+s^2)\) and \(-is/(1+s^2)\) applied to \(f\) to obtain
\(f_0,f_1\), and integrate by parts. Since \(1-p(s)=(1+s^2)^{-1}\),
choosing \(L_0\) large proves \(S_0\le I\).

Returning to \(t,u\), the kernel of \(1-p\) at the original
scale has diagonal \(K_0\). Only the principal value contributes
to the difference on the diagonal, with
\[
 \partial_t M_\sigma(t,u)|_{u=t}
   =i\sigma\left(\phi'(t)+\int\kappa(x)(t-x)g_J(t-x)^2\dd x\right).
\]
The sign in \(I-S_0\) gives \eqref{e:diag}. The difference
quotient also proves continuity of the kernel. The integral
in parentheses is the derivative of
\(-J^2(\kappa*g_J^2)(t)/2\). This primitive and \(\phi\) are
bounded. Integration by parts uses the total variation 2
of \(V^q\).
\end{proof}

\subsection{The trace of the remainder}
Take the \(r\) columns of \eqref{e:common} with \(Z_i=\cl T_iT_i^*\)
and use
\[
 \Tt=(QL_cT_1,\ldots,QL_cT_r),\qquad K=\Tt^*\Tt .
\]
This is one operator on the direct sum of \(r\) copies of
\(L^2(\R)\). We have
\begin{equation}\label{e:input}
 \|Y\|_q^q\le\cl^q\tr K^q,\qquad \rank K\le\dim\rang Q .
\end{equation}
For the single positive update one may instead take \(Q=L_c=I\)
and \(r=1\), giving equality. Use \(S_0,D_0\) from
Lemma~\ref{l:missing} on each summand with its own phase and
the same \(J,L_0\). Denote their direct sums by \(S_*,D_*\).
Then
\begin{equation}\label{e:tangent}
 \frac1r\tr D_*K^q\le (1-q)(K_0S+O_J(1))+2qS .
\end{equation}
Indeed use \(V\) as a multiplication operator on every summand.
Convexity of inversion, or completion of a square, gives
\[
 K(K+t)^{-1}\le V^2(V+t)^{-2}
                   +t(V+t)^{-1}K(V+t)^{-1}.
\]
Trace against \(D_*\), using \(D_*\le I\) for the second term.
The diagonal kernels of \(K\) on the summands are bounded by
\(2V(x)\), by \eqref{e:G} and \eqref{e:comm}. Integrating
against \(c_qt^{q-1}\dd t\), \(c_q=\sin(\pi q)/\pi\), gives
\eqref{e:tangent} since the first scalar term integrates to
\((1-q)V^q\) and the coefficient of the second diagonal to
\(qV^{q-1}\). All traces can be taken as positive sandwiches.
The diagonal trace formula for the first term follows by
compressing to a compact interval, using piecewise constant
projections there and passing to the limit by kernel continuity
and positivity. Increasing the intervals and using monotone
convergence justifies the formula on the line.

\section{Residues and the upper constant}\label{s:res}

\subsection{The two masses}
Continue to suppress the column index. Write \(\nu\) for the
spectral measure of \(u\) in the variable \(v=\log B\) and
\(\nu_c\) for that of \(L_cu\). Define
\begin{align}
 m_-(x)&=\int g_J(v-x)^2\ee^{-v-W(v)}\dd\nu(v),\nonumber\\
 m_+(x)&=\int g_J(v-x)^2\ee^{-W(v)}\dd\nu_c(v).\label{e:masses}
\end{align}
We use \(m_-\) on \(x<0\) and \(m_+\) on \(x\ge0\).
They are bounded by \(C_J\). For \(m_-\), the Lipschitz bound
on \(\log G\) gives \(W(v)=\log G(v)+O(1)\). On any unit
interval starting at \(w\), \(G(v)\ge c\ee^{-w}\nu([w,w+1])\).
Sum the resulting bounds with the Gaussian weight.

The positive mass satisfies \(\int_\R m_+\le1\).
For the negative one we have
\begin{align}
 \int_\R \ee^{av-v-W(v)}\dd\nu(v)
 &\le\iint \ee^{-v/2}P(v-t)
        \frac{\ee^{(a-1/2)t}}{G(t)}\dd t\dd\nu(v)\nonumber\\
 &=\frac1\pi\int_\R \ee^{at}(1-G(t)^{-1})\dd t
 \le \frac{2^a}{\pi a(1-a)} .\label{e:mellin}
\end{align}
The first step is Jensen applied to the probability \(P(v-t)\dd t\)
with mean \(v\). The identity uses
\(\ee^{-v/2}P(v-t)=\ee^{t/2}/(\pi(\ee^v+\ee^t))\).
The final integral is bounded using \(\min(1,2\ee^{-t})\)
in place of \(1-G^{-1}\). In particular
\begin{equation}\label{e:amass}
 a\int_{-\infty}^0 \ee^{ax}m_-(x)\dd x
 \le \ee^{a^2J^2/4}\frac{2^a}{\pi(1-a)} .
\end{equation}

\begin{lem}\label{l:residue}
Let \(0<\delta<1\). Write \(m=m_\pm\) on the respective
half-lines and \(\Delta(x)=\delta\) for \(x<0\),
\(\Delta(x)=\delta/(1+x)^2\) otherwise. With
\(A_J=4\pi^2\ee^{\pi^2/J^2}\) and
\(R(x,\xi)=\ee^{-2\pi|\xi|}
 +\id_{x\ge0}\min(1,(1+|\xi|)^6\ee^{-2x})\), one has
\begin{align}
 \|QL_cT h_{x,\xi}\|^2
 &\le U(x,\xi),\nonumber\\
 U(x,\xi)&=(1+\delta)A_J V(x)\ee^{-2\pi|\xi|}
    \big(m(x)+\Delta(x)+C_{J,\delta}R(x,\xi)\big).
 \label{e:U}
\end{align}
\end{lem}
\begin{proof}
In \(Th_{x,\xi}\) the denominator \(G(t)^{1/2}\) cancels
against that in \(A_\sigma(t)\), leaving \(F(t-i\sigma\pi)\).
Translate the integration line by \(2\pi i\sigma\). The new
boundary value has the same modulus \(G(t)^{-1/2}\).
The shifted integral has squared norm at most
\(C_JV(x)\ee^{-4\pi|\xi|}\), by the kernel bound after
\eqref{e:G}. The modulus of the shifted quadratic phase grows
at most exponentially in \(|t-x|\), absorbed by the Gaussian.
The shift crosses only the simple resolvent poles at
\(t=v+i\sigma\pi\). The bound on \(F\) in the strip justifies
closing the contour.

For the sum of residues the squared norm before applying
\(QL_c\) equals
\[
 A_J\ee^{-2\pi|\xi|}\int g_J(v-x)^2
       \ee^{-\beta v-2\pi\kappa(x)(v-x)-W(v)}\dd\nu(v).
\]
Here \(g_J\) evaluated at height \(\pi\) contributes
\(\ee^{\pi^2/J^2}\) in the square. On \(x<0\) the exponent
outside \(W\) is \(\theta x-v\), giving the stated term by
contractivity. On \(x\ge0\) it is \(-\beta x\).
Up to a scalar phase, after removing
\((A_JV(x))^{1/2}\ee^{-\pi|\xi|}\), the residue vector there
is \(f(B)u\), where
\[
 f(\ee^v)=g_J(v-x)\ee^{-W(v)/2}
          \exp\!\left(i(\xi-\sigma\pi/J^2)v+i\sigma\kappa(x)(v-x)^2/2\right).
\]
The shift of the frequency by \(-\sigma\pi/J^2\) comes from
\(g_J(v-x+i\sigma\pi)/g_J(v-x)
=\exp(\pi^2/(2J^2)-i\sigma\pi(v-x)/J^2)\).
Move \(L_c\) through \(f(B)\). The squared norm of
\(f(B)L_cu\) is \(m_+(x)\). To estimate the commutator,
extend \(\psi(y)=f(\ee^x y)\) by zero for \(y\le0\).
Changing variables \(y=\ee^w\) in its derivative integrals
shows
\(\|\psi\|_1+\|\psi'''\|_1\le C_J(1+|\xi|)^3\).
The Gaussian absorbs the exponential factors from derivatives
in \(y\), and the derivatives of \(W\) are bounded.
Fourier inversion and the integral formula for the commutator
with an exponential give
\[
 \|[L_c,f(B)]\|
 \le \ee^{-x}\|[L_c,B]\|
       \int_\R |s\widehat\psi(s)|\frac{\dd s}{2\pi}
 \le C_J\ee^{-x}(1+|\xi|)^3 .
\]
There is also the trivial bound \(C_J\). Combining the two
errors with the main vector by the squared triangle inequality
with slack \(1+\delta\) proves \eqref{e:U}.
\end{proof}

\subsection{Cancellation at low frequency}
Suppose now \(\beta\ge q^4\). Write
\[
 \Omega=V(x)^q\ee^{-2\pi q|\xi|},\qquad
 \mathcal V=\int_{\R^2}\Omega\dm=\frac{S}{2\pi^2q}
                      =\frac{1}{2\pi^2\theta\beta q^2}.
\]
For each column use its own \(U\) and \(m\) and the same
\(\Delta,J,\delta,L_0\). We claim
\begin{align}
 \int_{\R^2}p(\xi/L_0)U(x,\xi)^q\dm
 \le\ &\frac{((1+\delta)A_J)^q}{2\pi^2q}
          \int_\R V(x)^q(m(x)+\Delta(x))^q\dd x \nonumber\\
 &-K_0 S+o(S),\label{e:cancel}
\end{align}
where the error is uniform for fixed auxiliary parameters.
First omit \(C_{J,\delta}R\) from the parentheses in
\eqref{e:U}. The increase in their \(q\)th power on adding it
back is at most
\[
 C_{J,\delta}q\log(1+C_{J,\delta}R/\Delta),
\]
by boundedness of the full parentheses and \(1-\ee^{-u}\le u\).
Split the two summands of \(R\) inside the logarithm. For the
first, the frequency integral of the logarithm is bounded by
\(C_{J,\delta}(1+\log^2(1+x_+))\), by splitting where the
exponential reaches the floor. The error against \(\Omega\)
is \(O_{J,\delta}(q S(1+\log^2(1/q)))\) since \(b\ge q^5\).
For the second, integrate in \(x\ge0\) first. Up to
\(5\log(2+|\xi|)\) the logarithm is at most
\(C_{J,\delta}(1+\log(1+x))\), and the rest has bounded
integral by exponential decay. The error is
\(O_{J,\delta}(1+\log^2(1/q))=o(S)\).

For the term with \(m+\Delta\), integrate over all frequencies
then subtract the weight \(1-p(\xi/L_0)\). The subtracted
frequency integral tends to \(K_0\) by dominated convergence.
The remaining spatial integral is at least
\(\int V^q\Delta^q=(1-o(1))S\), since
\(q\int V^q\log(1+x_+)=O(qS(1+|\log q|))\).
This proves \eqref{e:cancel}.

For the negative half-line apply Jensen with the probability
\(a\ee^{ax}\dd x\) and for the positive half-line apply H\"older.
With
\[
 M_-=a\int_{x<0}\ee^{ax}(m_-+\Delta)\dd x,\qquad
 M_+=\int_{x\ge0}(m_++\Delta)\dd x
\]
we get
\begin{equation}\label{e:twoholders}
 \int_\R V^q(m+\Delta)^q\dd x
  \le \frac{M_-^q}a+d^{q-1}M_+^q,\quad
 M_-\le\frac{2^a\ee^{a^2J^2/4}}{\pi(1-a)}+\delta,\quad
 M_+\le1+\delta .
\end{equation}
For each vector \(h=h_{x,\xi}\) placed in its summand,
\(\ip{K^qh}{h}\le\|\Tt h\|^{2q}\le U^q\).
Thus \eqref{e:cancel} bounds \(r^{-1}\tr S_*K^q\) after
averaging. The term \(-K_0 S\) cancels the leading contribution
of \eqref{e:tangent}. Since
\(\pi^{-q}/a+d^{q-1}\sim S\) uniformly in this range,
\eqref{e:input} and \eqref{e:twoholders} give
\begin{equation}\label{e:upperq}
 \limsup_{q\downarrow0}
 \sup_{\beta\ge q^4,\,r\ge1}
   \frac{\Mq^q/\Nq-1}{q}
 \le \pi^2/J^2+\log(1+\delta)+\log(1+\pi\delta).
\end{equation}
First \(J,\delta\) and an admissible \(L_0\) were fixed.
Now let \(J\to\infty\) and \(\delta\downarrow0\).

\subsection{The dimensional loss}
We give a short estimate of the missing mass that will also
be used in the proof of Theorem~\ref{t:laws}. We refine
the preceding argument when
\(t_m=L+\log L+z+o(1)\) for finite \(z\), with
\(L=\log(1/q)\) and \(\theta\) in a fixed compact subinterval
of \((0,1)\). Let \(\Pi\) be the support projection of \(K\).
Applying Jensen to the normalized projection of a packet gives
\[
 \ip{K^qh}{h}\le\|\Pi h\|^{2-2q}\|\Tt h\|^{2q}
 \le (1-(1-q)(1-\|\Pi h\|^2))U^q.
\]
Write \(p_0=p(\xi/L_0)\) and use \(h^{(i)}\) for the packet
in the \(i\)th summand. Then
\[
 d_0(x,\xi)=\frac{p_0}{r}\sum_i\|\Pi h^{(i)}_{x,\xi}\|^2
     \ \le p_0,\qquad
 \int_{\R^2}d_0\dm=\frac1r\tr\Pi S_*\le m/r .
\]
The common compression in \eqref{e:common} is essential to
this count. On \(\Omega\ge\ee^{-2L}\) the floor in
\eqref{e:U} implies \(U^q\ge(1-o(1))\Omega\) uniformly,
since \(x_+\le2L/b\). The other region has total weight
\((1+2L)\ee^{-2L}\mathcal V=o(q\mathcal V)\).
Thus we can subtract from the upper bound on
\(r^{-1}\tr K^q\) at least
\begin{equation}\label{e:loss}
 (1-o(1))\int (p_0-d_0)\Omega\dm-o(q\mathcal V).
\end{equation}

The volume of \(\{\Omega\ge\ee^{-t}\}\) is
\(t^2/(4\pi^2\theta\beta q^2)\), by integrating two triangles.
Its complement has weight \((1+t)\ee^{-t}\mathcal V\).
Set \(\zeta=\ee^{-t_m}\), so the volume at \(\zeta\) is \(m/r\).
Using \(0\le d_0\le p_0\) gives
\begin{align*}
 \int(p_0-d_0)\Omega\dm
 &\ge\int p_0\min(\zeta,\Omega)\dm-\zeta\,m/r\\
 &= (1+t_m)\ee^{-t_m}\mathcal V
             -\int(1-p_0)\min(\zeta,\Omega)\dm .
\end{align*}
The last integral is at most \(K_0S(1+t_m)\ee^{-t_m}\),
using \(\Omega\le V^q\). Hence \eqref{e:loss} is at least
\((\ee^{-z}+o(1))q\mathcal V\). Since
\(\Nq/\cl^q\sim\mathcal V\), the proof of \eqref{e:upperq}
now gives
\begin{equation}\label{e:dimupper}
 \limsup_{q\downarrow0}
 \frac{\Mq(m)^q/\Nq-1}{q}\le-\ee^{-z}.
\end{equation}
This bound also holds for the positive rank-one supremum with
\(r=1\).

\section{The full range of powers}\label{s:tiny}

\subsection{A periodic estimate}
For \(\beta<q^4\) the floor on the positive half-line in the
preceding proof need not have \(q\)th power close to one on
the scale \(1/b\). Here the translated derivative alone gives
the constant. We include the requisite localization argument
for the derivative from \cite{mult}.

Use \eqref{e:symbol} and set
\[
 J_q=\int_\R\sigma_\theta(\xi)^q\fm,\qquad
 K(x,y)=\ee^{-\beta(x+y)/2}K_\theta(x-y).
\]
For a finitely supported probability \(\mu\) write \(K[\mu]\)
for the integral operator on \(L^2(\mu)\). If
\(0<\beta\le1/2\), \(0<q\le1/4\), and \(H\ge1\), then
\begin{equation}\label{e:loc}
 \sup_{\mu\ \mathrm{on}\ [0,\infty)}\tr K[\mu]^q
 \le \big((H+1)^{1-q}J_q+C/q\big)
          (1-\ee^{-dH})^{q-1}.
\end{equation}
To prove this, first take an interval of length \(H\) with
probability measure \(\nu\). Periodize the unweighted kernel
\(K_\theta\) with period \(P_0=H+1\) and remove the mean.
The remaining Fourier series consists of positive rank-one
terms on \(L^2(\nu)\) with eigenvalues
\(\sigma_\theta(2\pi k/P_0)/P_0\), \(k\ne0\).
The sum of their \(q\)th powers is bounded by
\(P_0^{1-q}J_q\) by monotonicity of the symbol.

For \(|u|>0\) expand
\[
 K_\theta(u)=\ee^{-\beta |u|/2}+
  \sum_{j\ge1}\big(\ee^{-(j+\beta/2)|u|}
                       -\ee^{-(j-\beta/2)|u|}\big).
\]
Only nonzero translates need this expansion. On \(|u|\le H\)
the sum of the nonzero translates at rate \(s\) is
\(2\cosh(su)/(\ee^{sP_0}-1)\), a kernel of rank at most two.
For \(s=j\pm\beta/2\) it is bounded by \(C\ee^{-s}\), so
the total cost in \(q\)th powers is \(O(1/q)\) by
\eqref{e:traceineq}. At \(s=\beta/2\) combine the translate
sum with the subtracted mean \(\sigma_\theta(0)/P_0\).
When \(\beta P_0\le2\), both equal \(4/(\beta P_0)+O(1)\)
uniformly by Taylor expansion. Otherwise both are bounded.
Their difference has bounded norm and rank at most three.
This proves the first factor of \eqref{e:loc} for the unweighted
operator on one interval.

Finally represent \(K[\mu]\) by the covariance of
\(\ee^{-\beta x/2}\sigma_\theta(\xi)^{1/2}\ee^{ix\xi}\).
Split the covariance over the intervals
\([jH,(j+1)H)\) of masses \(p_j\). Replace \(\ee^{-\beta x}\)
there by \(\ee^{-j\beta H}\) in positive order. The local bound
and \eqref{e:traceineq} reduce the remaining factor to
\(\sum_j p_j^q\ee^{-bjH}\), bounded by
\((1-\ee^{-dH})^{q-1}\) by H\"older. This proves \eqref{e:loc}.

The exact integral satisfies
\begin{align}
 J_q
 &=\frac{(4\pi^2\cl)^q}{2\pi^2}
     \int_0^\infty
        \frac{\ee^{-qy}\dd y}
        {(1-2\ee^{-y}\cos(\pi\beta)+\ee^{-2y})^q}
   =\frac{(4\pi^2\cl)^q}{2\pi^2 q}(1+O(q^2)).
 \label{e:symbint}
\end{align}
Uniformly in \(\beta\), the absolute difference of the integrand
from \(\ee^{-qy}\) is at most \(Cq(1+|\log y|)y^{-1/2}\)
on \((0,1)\) and \(Cq\ee^{-y}\) above 1. For \(\beta<q^4\)
take \(H=\beta^{-1/2}\). Then \(H^{-1}+dH=o(q)\), and
\[
 \frac{C/q}{H^{1-q}J_q}\le C'\beta^{(1-3q)/2}=o(q).
\]
Thus the right side of \eqref{e:loc} is at most
\((1+o(q))d^{q-1}J_q\).

\subsection{The general defect}
Write \(D=V_1V_2^*\) with two contractions having \(r\) columns.
In \eqref{e:defect} on \(t\ge1\) factor the integral as
\(F_1F_2^*\), using kernels
\(\cl^{1/2}t^{\theta/2}(A+t)^{-1}V_1\) and
\(\cl^{1/2}t^{\theta/2}(B+t)^{-1}V_2\) with Lebesgue measure.
Each \(F_iF_i^*\) is bounded by the translated integral
\eqref{e:der} for its own matrix. Apply \eqref{e:loc} to each
column. A column of norm less than one only decreases its bound.
By \eqref{e:traceineq} and \eqref{e:dyadic}, summing the latter
in groups of length \(r(2m+1)\), we obtain
\[
 \frac1r\|Y\|_q^q\le C\cl^q/q^2+
   (1-\tau)^{-\theta q}\tau^{-\beta q}(1+o(q))d^{q-1}J_q .
\]
The first term divided by \(d^{q-1}J_q\) is
\(O(\beta^{1-q}q^{-q})=o(q)\).
Let \(q\downarrow0\) and then \(\tau\downarrow0\).
As \(d^{q-1}J_q\le(1+O(q^2))\Nq\), this proves the required
upper bound in the remaining range.

\begin{proof}[Proof of Theorem~\ref{t:q}]
By \eqref{e:lowerconstant}, \eqref{e:upperq} and the preceding
estimate the two power sums are \(\Nq(1+o(q))\).
Factoring \(S\) from the parentheses in \eqref{e:normal} leaves
\[
 \beta\pi^{-q}+\theta b^q(1-q)^{1-q}.
\]
For \(\beta\ge q^4\), its logarithm is
\(q[-\beta\log\pi+\theta(\log b-1)]+O(q^2(1+\log^2 q))\).
For \(\beta<q^4\) the ratio of the first term to the second is
\(O(\beta^{1-q}q^{-q})=o(q)\), \(\log\theta=o(q)\)
and \(\beta|\log b|=o(1)\). This gives the same logarithmic
formula with an \(o(q)\) error, proving \eqref{e:sharp}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{c:gap}]
For \(k=r(n-1)+p,\ 1\le p\le r\),
\cite[Corollary~10.1]{h70} and \cite[Theorem~1.2]{h73} give
\[
 E_{k,r}=4\sqrt2\, n^{-1/4}\ee^{-\pi\sqrt n}
                  \exp(O(n^{-1/2}))
\]
uniformly in \(r,p\). For bounded \(n\) use rank-one copies
and the uniform operator norm bound to enlarge the constant.
Consequently
\begin{equation}\label{e:envelope}
 \frac1r\sum_k E_{k,r}^q=(4\sqrt2)^q
    2\Gamma(2-q/2)(\pi q)^{q/2-2}(1+O(q^2)).
\end{equation}
Indeed the main summand is decreasing, so replacing its sum
by the integral costs \(O(1)\). The exponent error costs at
most \(Cq\sum_{n\ge1} n^{-1/2}\ee^{-\pi q\sqrt n}=O(1)\).
The integral is of order \(q^{-2}\).
Use \((\log\Gamma)'(2)=1-\gamma\) in \eqref{e:envelope}.
By \eqref{e:equal} the normalized numerator is \(C_{1/2,q}\),
which by \eqref{e:sharp} is equivalent to
\[
 2\sqrt{2\pi q/\ee}\,\big(2/(\pi^2q^2)\big)^{1/q}.
\]
Division after taking the root gives the stated ratio.
\end{proof}

\section{The sharp constant with a dimension bound}\label{s:cut}

We give one proof for small and large \(t=t_m\). It applies to
the first \(m\) singular values in arbitrary dimension.
Write
\begin{equation}\label{e:zoom}
 R=2\pi\sqrt{\theta\beta m/r},\quad p=\max(q,1/R),\quad
 \alpha=q/p,\quad U=pR,\quad t=qR=\alpha U .
\end{equation}
Write \(L_p=\log(1/p)\). We have \(p\to0\) when \(q\downarrow0,\ R\to\infty\). If \(q<p\)
then \(U=1\). We prove the equivalent first for
\(1\le U\le 2L_p\). Only the lower bound needs the upper
restriction on \(U\). In the proof one can replace \(2L_p\)
by any fixed multiple of \(L_p\). Set
\begin{align}
 w(y)&=\alpha^{-1}(\ee^{-\alpha y}-\ee^{-t})_+,\qquad
 F=\int_0^\infty w=F_t/\alpha^2,\qquad
 g=w/F=\alpha\varrho_t(\alpha\,\cdot),\nonumber\\
 a_p&=\theta p,\quad b_p=\beta p,\quad
 S_p=\frac{1}{\theta\beta p},\qquad
 \mathcal V_p=\frac1{2\pi^2\theta\beta p^2},\qquad
 \frac mr=\frac{U^2}2\mathcal V_p .\label{e:scaled}
\end{align}
The factor \(\alpha^{-1}\) keeps the mass \(F\) bounded above
and away from zero. For \(U=1\) use
\(w(y)=\int_y^1\ee^{-\alpha s}\dd s\) on \([0,1]\).
For \(\alpha=1\) use \(F\ge F_1\).
In both cases \(g(y)\le C\ee^{-y}\) and \(\int g\log g\) is
bounded. Put
\begin{align}
 \chi&=\begin{cases}1,&\beta\ge p^4,\\ b_p,&\beta<p^4,\end{cases}
 & D_p&=-\beta\log\pi+\theta\left(\log b_p+\int g\log g\right)
                    -\log\chi.\label{e:chi}
\end{align}
Here and below integrals of densities without limits are over
the nonnegative half-line. We have \(D_p=O(1+L_p)\). For \(\chi=b_p\) use
\(\beta|\log b_p|=o(1)\), giving \(D_p=\int g\log g+o(1)\).
For the restricted supremum and also for the unrestricted
prefix supremum we will prove
\begin{equation}\label{e:targetfinite}
 \frac{\Mq(m)^q}{(4\pi^2\cl\chi)^q\mathcal V_p}
     =F(1+qD_p)+o(q).
\end{equation}
Indeed \(\mathcal V_p F=\mathcal V F_t\) with
\(\mathcal V=1/(2\pi^2\theta\beta q^2)\), and
\(\log b_p+\int g\log g=\log(\beta q)-\mathfrak h_t\).
Uniformity of the error in \eqref{e:targetfinite} includes
arbitrarily small ratios \(q/p\).

\subsection{Truncating the resolvent integral}
For \(\gamma=\ee^{-R}\) put
\[
 H_{q,\gamma}(u)=c_q\int_\gamma^\infty
                  \frac{u}{u+s}s^{q-1}\dd s,\qquad
 \Psi(v)=\int_0^\infty H_{q,\gamma}(v\ee^{-z/p})\dd z .
\]
Abbreviate \(H_{q,\gamma}\) to \(H_\gamma\).
For any matrix \(C\),
\begin{equation}\label{e:hm}
 \sum_{j\le m}s_j(C)^q\le m\ee^{-t}+\tr H_\gamma(|C|).
\end{equation}
In fact \((u^q-\ee^{-t})_+\le H_\gamma(u)\le u^q\) by the
integral over \(0<s<\gamma\). The function is increasing
in positive order and concave. Two useful trace bounds are
\begin{align}
 \tr H_\gamma(|A+B|)
  &\le \tr H_\gamma(|A|)+\tr H_\gamma(|B|),\nonumber\\
 2\tr H_\gamma(|AB^*|)
  &\le \tr H_\gamma(AA^*)+\tr H_\gamma(BB^*).
 \label{e:cuttrace}
\end{align}
For the first use the truncation proof of \eqref{e:traceineq},
integrating \(\min(u,s)\) against \(-H_\gamma''(s)\dd s\).
For the second use the same exterior power proof, since
\(x\mapsto H_\gamma(\ee^x)\) is convex. In fact
\[
 uH_\gamma'(u)=c_q u^q\int_{\gamma/u}^{\infty}
                \frac{s^q}{(1+s)^2}\dd s
\]
is increasing. Apply scalar convexity to the mean of the
two logs after log-majorization.

A comparison of weights will keep track of the factor \(q\).
On \(s\ge\gamma\) we have
\begin{equation}\label{e:compareweight}
 c_q s^{q-1}\le C\alpha c_p s^{p-1}.
\end{equation}
For \(q<p\) use \((p-q)R\le1\).
Thus \(H_\gamma\le C\alpha H_{p,\gamma}\le C\alpha u^p\),
and the corresponding increment bounds hold on every interval,
since the integrands increase. In particular
\(uH_\gamma'(u)\le Cq u^p\).

We need two scalar estimates.
\begin{align}
 0\le H_\gamma(u)-(u^q-\ee^{-t})_+
 &\le C\ee^{-t}
  \begin{cases}
    q^2+q\gamma/u,&u\ge\gamma,\\
    qu/\gamma,&u<\gamma,
  \end{cases}\label{e:cuterror}\\
 \int_0^\infty\Psi(A(y)\ee^{-y/p})\dd y
 &= F-\tfrac12 U^2\ee^{-t}
  +q\int_0^\infty w(y)\log A(y)\dd y+o(q)
       \label{e:psicut}
\end{align}
when \(A>0\) and \(|\log A(y)|\le C(1+L_p+y)\).
In \eqref{e:cuterror} use \(c_q/q=1+O(q^2)\) on
\(0<s<\gamma\) for the first case and \(u/(u+s)\le u/s\)
for the second. For \eqref{e:psicut} first take \(A=1\).
Integrate \eqref{e:cuterror} with \(u=\ee^{-(y+z)/p}\).
The integral of the positive part over the quadrant is
\(\int_0^U v(\ee^{-\alpha v}-\ee^{-t})\dd v
=F-U^2\ee^{-t}/2\). The error is \(O(qp)\), since
\[
 \ee^{-t}\int_0^\infty v
       (q^2\id_{v\le U}+q\ee^{-|v-U|/p})\dd v=O(qp).
\]
Here \((1+U)^k\ee^{-t}\) is bounded for each fixed \(k\).
For Taylor expansion in \(\log A\) use
\(v\Psi'(v)=pH_\gamma(v)\). The bound on \(vH_\gamma'(v)\)
gives integrated remainder \(O(qp(1+L_p^2))\), using
\(\ee^{-y}\exp(Cp(1+L_p+y))\) as an envelope.
In the linear term replace \(H_\gamma(\ee^{-y/p})\)
by \(\alpha w(y)\) using \eqref{e:cuterror}. The error here is
\(O(qp^2(1+L_p))\), proving \eqref{e:psicut}.

\subsection{A local form of the negative mass bound}
For each column in \eqref{e:masses},
\begin{equation}\label{e:negcut}
 \int_0^\infty w(y)\,m_-(-y/a_p)\dd y
                     \le F/\pi+o(1)
\end{equation}
for fixed \(J\), uniformly over the spectra.
To see this, restrict the density \(P\) of \eqref{e:factor}
to \([-N,N]\) and renormalize to \(P_N\). As \(\log G\) is
1-Lipschitz, replacing \(P\) by \(P_N\) changes \(W\)
by at most \(C(1+N)\ee^{-N/2}\) for \(N\ge1\). The truncated
law still has mean zero. For any nonnegative bounded integrable
weight \(f\) of bounded variation apply the Jensen argument of
\eqref{e:mellin} at exponent zero to obtain
\begin{align*}
 \int f(v)\ee^{-v-W(v)}\dd\nu(v)
 &\le\frac{1+O((1+N)\ee^{-N/2})}{\pi}
     \int_\R \sup_{|v-u|\le N} f(v)\,(1-G(u)^{-1})\dd u\\
 &\le\frac{1+O((1+N)\ee^{-N/2})}{\pi}
      \left(\int f +2N\,\operatorname{Var}(f)\right).
\end{align*}
Indeed the excess over \(f(u)\) is bounded by the variation
on \([u-N,u+N]\). Use translates of
\(a_p w(-a_p v)\id_{v<0}\), of integral \(F\) and variation
at most \(2a_p\), and average the translates with \(g_J^2\).
Taking \(N=L_p\) proves \eqref{e:negcut}.

\subsection{The cut integral for the packets}
Assume \(\beta\ge p^4\).
Use \eqref{e:hm} for \(K/(4\pi^2)\) in \eqref{e:input}.
For the unrestricted prefix take \(Q\) in \eqref{e:common}
on at most the first \(m\) positive eigenvectors. The left
side of \eqref{e:input} then becomes the sum over that prefix.
For each column set
\[
 V_0(x)=\theta x_-+\beta x_+,\quad
 B_J=(1+\delta)\ee^{\pi^2/J^2},\quad
 A(x)=B_J(m_\pm(x)+\Delta(x))
\]
on the indicated half-line. For fixed \(J,\delta,L_0\)
we claim
\begin{equation}
 \frac1r\tr H_\gamma(K/(4\pi^2))
 \ \le\ \frac1r\sum_{i=1}^r
       \int_{\R^2} H_\gamma\big(A_i(x)V(x)\ee^{-2\pi|\xi|}\big)\dm
       +o(\alpha S_p),
 \label{e:cutframe_aux}
\end{equation}
where \(A_i\) refers to the \(i\)th column.
The desired order follows since
\(\alpha S_p=2\pi^2 q\mathcal V_p\).

For the \(D_*\) term integrate the tangent proof of
\eqref{e:tangent} from \(\gamma\) upwards with comparison
operator \(V\). By \eqref{e:compareweight} the mixed term
costs \(O(\alpha p S_p)\) per column. For the other term
bound \(V^2/(V+s)^2\) by \(V/(V+s)\), then use
\eqref{e:cuterror} and \eqref{e:diag}. The upper bound per column is
\[
 K_0\int_\R (V^q-\ee^{-t})_+\dd x+o(\alpha S_p).
\]
Indeed the integrated scalar error is \(O(qp S_p)\) on
setting \(y=pV_0(x)\). The bounded primitive in
Lemma~\ref{l:missing} gives an \(O_J(\alpha)\) error as
the cutoff weight has variation \(2(1-\ee^{-t})=O(\alpha)\).

For the \(S_*\) term apply scalar Jensen to the packets, then
\eqref{e:U}. Dropping the error containing \(R(x,\xi)\)
costs \(o(\alpha S_p)\) by the increment comparison following
\eqref{e:compareweight} and the estimates in \eqref{e:cancel}
at exponent \(p\). In the subtracted band of weight
\(1-p_0=L_0^2/(L_0^2+\xi^2)\), replace
\(H_\gamma(A_i V\ee^{-2\pi|\xi|})\) by
\((V^q-\ee^{-t})_+\). For bounded frequencies the integrated
error is \(o(\alpha S_p)\) by the same increment comparison,
\eqref{e:cuterror} and
\[
 |\log A_i(x)|\le C_{J,\delta}(1+L_p+pV_0(x)),
\]
using \(b_p\ge p^5\) and the floor \(\Delta\).
More explicitly the change to \(H_\gamma(V)\) costs
\(O_{J,\delta}(\alpha p S_p(1+L_p+|\xi|))\) for bounded
\(\xi\). For the remaining frequencies use
\(C_{J,\delta}\alpha V^p\) and integrability of \(1-p_0\).
This proves the cancellation in \eqref{e:cutframe_aux}.

The frequency integral is \(\Psi(A_i V)/(2\pi^2p)\).
Apply \eqref{e:psicut} with \(y=-a_p x\) on the negative
side and \(y=b_p x\) on the positive side. The respective
proportions of \(\mathcal V_p\) are \(\beta,\theta\).
On the negative side Jensen and \eqref{e:negcut} bound the
logarithmic integral by
\[
 F\{\log B_J+\log(1/\pi+\delta)\}+o(1).
\]
On the positive side \(m_++\Delta\) has integral at most
\(1+\delta\). Jensen relative to \(g\) gives
\[
 \int_0^\infty w(y)\log A_i(y/b_p)\dd y
 \le F\left\{\log B_J+\log b_p+\int g\log g+\log(1+\delta)\right\}.
\]
In \eqref{e:hm} the added term contributes
\(m\ee^{-t}/(r\mathcal V_p)=U^2\ee^{-t}/2\).
Taking the limits in \(J,\delta\) proves the upper
estimate in \eqref{e:targetfinite}.

\subsection{The cut integral for the derivative}
Assume \(\beta<p^4\). For fixed \(0<\tau\le1/2\)
put \(\kappa=(1-\tau)^{-\theta}\tau^{-\beta}\) and divide
\(Y\) by \(4\pi^2\cl b_p\kappa\) before applying
\eqref{e:hm}. Use \eqref{e:cuttrace} for the low and high
parts of Section~\ref{s:tiny}, then for the high part
\(F_1 F_2^*\). By \eqref{e:compareweight} the low part
costs at most \(C\alpha\) times its normalized power sum
at \(p\), which is \(o(p\mathcal V_p)\) per column by
\eqref{e:dyadic} and \(\beta<p^4\). It remains to bound
the average of the cut traces of the two normalized
derivative estimates for \(F_i F_i^*\).

For each such estimate split the trace of \(H_\gamma\)
first over columns and then in covariance coordinates
over the intervals in the proof of \eqref{e:loc}.
Use the periodic decomposition there, adding the positive
parts of its self-adjoint corrections as upper bounds.
These corrections together cost \(o(q\mathcal V_p)\)
per column by \eqref{e:compareweight} and the estimate
following \eqref{e:symbint} at exponent \(p\), with
normalization \((4\pi^2\cl b_p)^{-p}\) for the power sum.
The splittings use positive order, subadditivity and equality
of the nonzero spectra of the Gram and covariance operators.

Write \(H=\beta^{-1/2},\ P_0=H+1\), and use masses \(p_j\)
with \(\sum p_j\le1\) for one column. Thus the remaining
terms are bounded by the sum over \(j\ge0,\ k\ne0\) of
\begin{equation}\label{e:periodcut}
 H_\gamma\left(\frac{p_j\ee^{-j\beta H}}{b_pP_0}
          \frac{\sigma_\theta(2\pi k/P_0)}{4\pi^2\cl}\right).
\end{equation}
We can replace the symbol ratio by
\(\exp(-4\pi^2|k|/P_0)\) for an upper bound at cost
\(o(q\mathcal V_p)\). Indeed, with \(v=4\pi^2|k|/P_0\),
the increase above the replacement is bounded by
\(C\alpha\) times the prefactor to power \(p\) times
\[
 \ee^{-pv}\big((1-\ee^{-v})^{-2p}-1\big)
\]
by the increment estimate after \eqref{e:compareweight}.
This last function is decreasing, of integral \(O(p)\)
as in \eqref{e:symbint}. Sum first over \(k\) by comparison
with its integral, then use
\(\sum p_j^p\ee^{-jb_pH}\le(1-\ee^{-b_pH/(1-p)})^{p-1}\).
The error divided by \(\mathcal V_p\) is \(O(\alpha p^2)\).

Sum the replaced terms over \(k\) by the decreasing integral.
Set \(a(y)=p_j/(b_p H)\) on \(jb_pH\le y<(j+1)b_pH\).
Since \(H_\gamma(cu)\le cH_\gamma(u)\) for \(c\ge1\),
replacing \(\ee^{-j\beta H}\) by \(\ee^{-y/p}\) costs at
most a factor \(\ee^{\beta H}\). After division by
\(\mathcal V_p\) our bound becomes
\[
 \frac{\theta P_0}{H}\ee^{\beta H}
       \int_0^\infty\Psi(a(y)\ee^{-y/p})\dd y+o(q).
\]
The prefactor is \(1+O(p^2)\) and the integral is
\(O(\alpha)\), by \eqref{e:compareweight} and H\"older
applied to \(\int a(y)^p\ee^{-y}\dd y\).
To maximize the integral under \(\int a\le1\), take its
tangent at
\[
 h(y)=\frac{w(y)+\eps\ee^{-y}}{F+\eps}.
\]
For fixed \(\eps>0\) the tangent slope in \(a\) satisfies
\[
 \frac{p H_\gamma(h(y)\ee^{-y/p})}{h(y)}
     \le q(F+\eps+O_\eps(p)).
\]
Indeed \(c_\eps\ee^{-y}\le h(y)\le C_\eps\ee^{-y}\).
For \(y\le U\) use \eqref{e:cuterror} at \(\ee^{-y/p}\),
\(\ee^{-t}\le\ee\cdot\ee^{-y}\), and the increment bound
to allow \(h>1\). For \(y>U\) use
\(H_\gamma(u)\le Cq\gamma^{q-1}u\).
The slope integrated against \(h\) is \(qF+O_\eps(qp)\).
This follows from \eqref{e:cuterror} and the integrated
increment bound
\[
 \int_0^\infty\left|H_\gamma(h(y)\ee^{-y/p})-
     H_\gamma(\ee^{-y/p})\right|\dd y
 \le C\alpha\int_0^\infty\ee^{-y}|h(y)^p-1|\dd y=O_\eps(q).
\]
Hence passing from \(h\) to \(a\) can increase the integral
by at most \(q\eps+O_\eps(qp)\).
Use \eqref{e:psicut} for \(h\) and
\(\int w\log h\le F\int g\log g\).
Adding the single dimension term in \eqref{e:hm} and
restoring \(\kappa^q\) proves the upper bound in
\eqref{e:targetfinite} on letting \(\eps,\tau\downarrow0\).
Here \(\beta|\log\tau|\to0\) for each fixed \(\tau\).

\section{An extremizing measure in the prescribed dimension}\label{s:finite}

We prove the lower bound in \eqref{e:targetfinite} first for
a positive rank-one update in dimension \(n\). Use
\eqref{e:zoom}--\eqref{e:scaled} with \(r=1,\ m=n\),
and keep \(1\le U\le2L_p\).
A continuous measure gives the required first \(n\) terms
in the power sum. Quadrature preserves all but a narrow
band of these terms. Interpolation bounds the loss in that band.
When \(q\) is very small even a single zero can be expensive,
so the construction uses exactly \(n\) nodes.

\subsection{The density}
Fix an integer \(l\ge4\) and put
\begin{equation}\label{e:smooth}
 h(y)=Z^{-1}\left(\frac{\ee^{-y}}l+
 \frac{\ee^{-\alpha y}-\ee^{-\alpha U}}
      {\alpha(1-\ee^{l(y-U)})}\right),\qquad
 \int_0^\infty h(y)\dd y=1 .
\end{equation}
Use the continuous value at \(y=U\) and the same formula
at \(y<0\). On \(y\ge0\) the second term in parentheses
exceeds \(w(y)\) by a number between zero and
\(|y-U|/(\ee^{l|y-U|}-1)\), by the mean value theorem.
This last function integrates over the line to
\(\pi^2/(3l^2)\), by a geometric series. Thus
\(F\le Z\le F+2/l\), and
\begin{equation}\label{e:ht}
 F\int g\log g-F\log(1+2/(lF))
 \le\int_0^\infty w\log h
 \le F\int g\log g .
\end{equation}
The upper bound is Jensen. The lower bound uses \(h\ge w/(F+2/l)\).

We record uniform bounds for \eqref{e:smooth}.
On the real line \(h(y)\asymp_l\ee^{-y}\). For \(\alpha=1\)
use the geometric sum formula. For \(U=1\), use the mean
value bound on \(y\ge0\), and bound the numerator divided
by \(\alpha\) at \(y<0\) by \(\int_y^1\ee^{-\alpha s}\dd s
\le\ee^{-y}\). The second term in parentheses can be written
\[
 \frac{\ee^{-\alpha y}}l
 \frac{\int_0^1\ee^{\alpha s(y-U)}\dd s}
      {\int_0^1\ee^{ls(y-U)}\dd s} .
\]
This gives a real log slope bounded by \(l+1\) in absolute
value. It also proves analyticity and the bound
\(C_l\ee^{-\re y}\) on \(|\im y|\le 1/l\), since the
denominator has real part at least \(\cos(1)\) times its
value at \(\re y\).

Define \(\rho\) by dividing the following expression by its
integral \(Z_\rho\) over the line.
\begin{equation}\label{e:rhot}
 \frac{b_p h(b_p v)}{1+\ee^{-v}}
       +\epsilon_0\frac{\ee^{v/2}}{1+\ee^v},
 \qquad
 \epsilon_0=
 \begin{cases}
 \eps,&\chi=1,\\
 0,&\chi=b_p .
 \end{cases}
\end{equation}
Here \(0<\eps<1/4\) is fixed for now.
We have \(Z_\rho=1+\pi\epsilon_0+O_l(b_p)\), by comparison
with \(b_p h(b_p v)\) on \(v\ge0\) and integration of
\(O_l(b_p\ee^{(1-b_p)v})\) on \(v<0\) for the first term.
The log slope of \(\rho\) is bounded for fixed \(l\).
For small \(p\), \(h(b_p v)\) is analytic in \(|\im v|\le\pi\)
and bounded there by \(C_l\ee^{-b_p\re v}\).

We work with two continuous operators, denoting either by \(T\).
When \(\chi=1\), use \eqref{e:kernel}, with \(G\) for the
probability density \(\rho\). When \(\chi=b_p\), use a derivative
model justified below. In the notation \(T=l_1\Kk l_2\), where
\(\Kk\) is convolution by \(k(v)=1/(2\cosh(v/2))\), the two
choices are
\begin{equation}\label{e:weights}
 (l_1(v),l_2(x))=
 \begin{cases}
 (\sqrt{\rho(v)}\,\ee^{-v/2},\,\ee^{\theta x/2}/\sqrt{G(x)}),
                                        &\chi=1,\\
 (\sqrt{\rho(v)\ee^{-\beta v}/b_p},\,1),&\chi=b_p .
 \end{cases}
\end{equation}
Set \(W=(l_1l_2)^2,\ B_c=T^*T\).
In both cases \(W\le C_{\eps,l} V^{1-2p}\) and \(\log W\)
is Lipschitz with constant \(C_l\). In the first case use
\(G(v)\asymp_{\eps,l}\ee^{v_-/2}\), as in \eqref{e:Gc}.
For \(v\le0\) the first term of \eqref{e:rhot} contributes
\(O_l(\ee^{-b_p v})\) to \(G(v)\), by the beta integral
for \(\int\ee^{(1-b_p)x}/(\ee^x+\ee^v)\dd x\).
In the second case the negative-side bound on \(W\) uses
\(\ee^{(\theta-b_p)v}\) on \(v<0\).
In particular \(\int W^q<\infty\).
The operators are Hilbert--Schmidt. For the second this
uses \(\int W<\infty\), and for the first it follows from
the kernel bound after \eqref{e:G}.

\subsection{A lower bound for a prefix}
Let \(\lambda_j\) be the decreasing eigenvalues of \(B_c\).
We claim
\begin{equation}\label{e:prefix}
 \frac{\sum_{j\le n}\lambda_j^q}{(4\pi^2)^q\mathcal V_p}
   \ge F(1+qD_p)-O(q(\eps+1/l))-o(q).
\end{equation}
The little-oh term may depend on \(l,\eps\).
The log-majorization argument in \eqref{e:alt} holds for each
prefix. It bounds the sum below by the first \(n\) eigenvalues,
summed, of \(W^{q/2}\Kk^{2q}W^{q/2}\).
Indeed take the comparison first on a compact interval
as there, and then increase the interval. The products
\(\Kk^q W^{q/2}\) with the input truncated converge in
Hilbert--Schmidt norm by \(\int W^q<\infty\).

Use \(V_0(x)=\theta x_-+\beta x_+\). Integrating
\(g_{x,\xi}g_{x,\xi}^*\) with \(J=1\) over
\[
 \mathcal R=\{(x,\xi):qV_0(x)+2\pi q|\xi|\le t\}
\]
with measure \(\dd x\,\dd\xi/(2\pi)\) gives a positive contraction
of trace \(n\), by \eqref{e:frame} and the two triangle areas.
Testing against it gives
\begin{equation}\label{e:phaselower}
 \sum_{j\le n}\lambda_j^q
 \ \ge\ (4\pi^2)^q
    \int_{\mathcal R} W(x)^q\ee^{-2\pi q|\xi|}\dm
                  -O_{\eps,l}(qp\mathcal V_p).
\end{equation}
We justify the error. At fixed \(x\) put
\(b_x(v)=W(v)^{q/2}g_1(v-x)\).
The integral of \((\pi/\cosh(\pi\xi))^{2q}\) over any frequency
interval differs from the integral of
\((4\pi^2)^q\ee^{-2\pi q|\xi|}\) by \(O(q)\) by
\eqref{e:fourier}. Translating a symmetric interval by \(\omega\)
changes the latter integral by \(O(q\omega^2)\). Its first
derivative in the translation vanishes at zero and is Lipschitz
with constant \(O(q)\), by the two endpoint values.
Plancherel bounds the frequency error by a constant times
\[
 q\int_{V_0(x)\le R}(\|b_x\|_2^2+\|b_x'\|_2^2)\dd x
                  =O_{\eps,l}(qS_p).
\]
For \(q=p\) use \(\int W^p=O_{\eps,l}(S_p)\), the log slope
bound and Gaussian moments. For \(q<p\) the integrand is
bounded and the interval has length \(S_p\).

The resulting spatial average uses \(g_1^2*W^q\) in place of
\(W^q\). Move this convolution onto
\(\zeta(x)=(1-\ee^{-t+q V_0(x)})_+\) obtained after frequency
integration, apart from \(1/(2\pi^2q)\). The distributional
second derivative of \(\zeta\) has total variation \(O(q)\).
Indeed its ordinary derivative is monotone on each of the
two intervals cut out by \(0<V_0(x)<R\), with jumps of size
\(O(q)\) at the three endpoints. Hence
\(\|g_1^2*\zeta-\zeta\|_1=O(q)\) by integrating the second
symmetric difference against \(g_1^2\).
For \(q=p\) this gives spatial error \(O_{\eps,l}(1)\).
For \(q<p\) we need an error tending to zero with \(\alpha\).
The same argument with a weight gives
\[
 \int_\R(1+L_p+V_0(x))\, |g_1^2*\zeta-\zeta|(x)\dd x
      \le C q(1+L_p+R).
\]
In fact the second difference at offset \(v\) is the
convolution of \(\zeta''\) with \((|v|-|\cdot|)_+\).
The measure is supported on \(V_0\le R\) and \(V_0\) is
1-Lipschitz, so the extra factor costs at most
\(1+L_p+R+|v|\) before Gaussian integration.
The bounds on \(W\) below give
\[
 |1-W^q|\le C_{\eps,l}q(1+L_p+V_0).
\]
Subtract 1 from \(W^q\) against the difference of equal-mass
weights. Including \(1/(2\pi^2q)\), the resulting spatial error
is \(O_{\eps,l}(qR)=O_{\eps,l}(\alpha)\). This proves
\eqref{e:phaselower}.

For \(\chi=1\) and \(x<0\), using the second term of
\eqref{e:rhot} and its own contribution to \(G\) gives
\[
 W(x)\ge\pi^{-1}\ee^{\theta x}
                   \exp(-C_{\eps,l}\ee^{x/4})
\]
as in Section~\ref{s:exactlower}.
For \(\chi=b_p\) at \(x<0\) use
\(W(x)\ge c_l\ee^{(\theta-b_p)x}\ge c_l\ee^{\theta x}\).
For both models and \(x\ge0\),
\[
 W(x)\ge \frac{b_p h(b_p x)}{\chi Z_\rho}
                   \ee^{-\beta x}(1+\ee^{-x})^{-2}.
\]
These estimates imply the claimed bound on \(|1-W^q|\);
for \(\chi=1\) use \(b_p\ge p^5\).
After integration over frequency and division by \(\mathcal V_p\),
the integral in \eqref{e:phaselower} becomes the sum over the
two sides of
\[
 \int_0^U w(y)\big(W(x)/V(x)\big)^q\dd y,\qquad y=pV_0(x),
\]
with weights \(\beta,\theta\), respectively. Use
\(\ee^s\ge1+s\) on each ratio to power \(q\). Each integrable
logarithmic loss in \(x\) contributes \(O_{\eps,l}(qp)\).
The other terms give \eqref{e:prefix} by \eqref{e:ht}.
For \(\chi=b_p\) the negative-side logarithm can be bounded
below by a constant depending on \(l\), at a cost \(O_l(q\beta)\).
We keep its constant term even when \(\beta\) is small.

We also need a coarse count. For some constant \(C_{\eps,l}\)
we have
\begin{equation}\label{e:rough}
 -\log\lambda_j\le
       2\pi\sqrt{\theta\beta j}\,(1+C_{\eps,l}p)+C_{\eps,l} L_p.
\end{equation}
For \(\chi=1\) use Lemma~\ref{l:inv} with the split factors
of \eqref{e:K}. They are bounded with uniformly bounded log
slopes for fixed \(\eps,l\). In the count the product squared
is \(W\). The displayed lower bounds for \(W\) give slopes
\(\theta\) and \(\beta+b_p\), with a vertical loss at most
\(C_{\eps,l} L_p\) in the logarithm. Integrating the two
triangles proves \eqref{e:rough}. For \(\chi=b_p\) use
Lemma~\ref{l:inv} with convolution parameter zero, which the
same proof allows, and \(W_2=1\). The positive half-line alone
gives slope \(\beta+b_p\), and \(1/\theta=1+O(p^4)\).

\subsection{Quadrature}
Set
\[
 H=\sqrt{(1-p^2)R^2+(16L_p)^2},\qquad h_*=\pi(1-p^2).
\]
Then \(H=R+O(L_p^2/R)\). On \(|\im v|<\pi\) define
\(\Phi(0)=0\) and
\begin{equation}\label{e:phi}
 2\pi h_*\,\Phi'(v)
  =H-\theta\log(1+\ee^{-v})-\beta\log(1+\ee^v),
\end{equation}
with real logarithms on the real axis. Take a half-integer \(a_0\)
nearest to \(\beta n\). We choose endpoints satisfying
\begin{align*}
 \Phi(-A_0)&=-a_0,  & H-\theta A_0&=16L_p+O(1/L_p),\\
 \Phi(B_0)&=n-a_0, & H-\beta B_0&=16L_p+O(1/L_p).
\end{align*}
Indeed replacing the two log terms with their weights in
\eqref{e:phi} by \(V_0\) changes the phase by \(O(1)\), since
the difference of the weighted sum and \(V_0\) is
\(\log(1+\ee^{-|v|})\) on the line. With that replacement the
absolute phases at \(H-V_0=16L_p\) are precisely
\(\beta n,\theta n\), since
\(H^2-(16L_p)^2=(1-p^2)R^2\). There \(\Phi'\asymp L_p\),
so an \(O(1/L_p)\) displacement on either side suffices.
The nodes \(v_i\) with integer \(\Phi(v_i)\) on this interval
have weights \(\omega_i=1/\Phi'(v_i)\) and number
\begin{equation}\label{e:nodes}
 N=\Phi(B_0)-\Phi(-A_0)=n .
\end{equation}

For \(p_i=\omega_i\rho(v_i)\), set \(Z_d=\sum p_i\).
Each node is the center in the \(\Phi\) coordinate of
a cell of length one in that coordinate. In real coordinates
the cells have lengths \(O(1/L_p)\), equal to
\((1+o(1))\omega_i\) uniformly since \(\Phi''\) is bounded
and \(\Phi'\gtrsim L_p\). By the log slope bounds we have
\begin{equation}\label{e:discG}
 Z_d\le1+o(1),\qquad
 Z_d+\sum_i\frac{p_i}{\ee^{v_i}+\ee^x}\le(1+o(1))G(x)
                   \quad(\chi=1)
\end{equation}
uniformly in \(x\). Only the integrals over the cells are needed.
At fixed \(t\) a positive fraction of the mass can lie outside.

In the input space put \(f_v(x)=k(v-x)l_2(x)\) and
\[
 B_c=\int_\R l_1(v)^2 f_v f_v^*\dd v,\qquad
 B_d=\sum_i\omega_i l_1(v_i)^2 f_{v_i} f_{v_i}^* .
\]
Let \(P_0=I\) except when \(\chi=1,\ \theta>1/2\), in which
case \(P_0\) projects off the one direction
\begin{equation}\label{e:remove}
 \id_{x\ge-A_0}\,\ee^{-\beta x/2}G(x)^{-1/2}.
\end{equation}

\begin{lem}\label{l:quad}
For fixed \(\eps,l\) there is a constant \(C_{\eps,l}\) such that
\[
 \|P_0(B_c-B_d)P_0\|_1
       \le \frac1{\theta\beta}\exp(-H+C_{\eps,l} L_p).
\]
\end{lem}
\begin{proof}
Consider the kernel
\(F(v;x,y)=l_1(v)^2(P_0 f_v)(x)(P_0 f_v)(y)\)
without conjugation in the continuation. Here \(l_1^2\)
is continued directly from \eqref{e:weights}. This rank-one
kernel has trace norm \(|l_1(v)^2|\|P_0 f_v\|_2^2\).
The vector \(f_v\) is analytic in \(L^2\) on the open strip
by local domination. With \(v=s+iu,\ -A_0\le s\le B_0,\ |u|\le h_*\),
we claim
\begin{equation}\label{e:strip}
 \|F(v)\|_1\le C_{\eps,l}\,p^{-C}\ee^{-V_0(s)} .
\end{equation}
In all estimates
\(|\ee^v+\ee^x|\ge c p^2(\ee^s+\ee^x)\).
When \(\chi=b_p\), \(\|k(v-\cdot)\|_2^2\le C p^{-4}\).
The other factor is bounded by \(C_l p^{-2}\ee^{-V_0(s)}\)
using \(b_p A_0=O(\beta L_p)=o(1)\) on the negative side.
The integrals on the real tails are bounded by
\(C_l(\ee^{-\theta A_0}/\theta+\ee^{-\beta B_0}/\beta)\)
using the negative slope \(\theta-b_p\) and the positive slope
\(\beta+b_p\).

For \(\chi=1\) write \(f_v^\circ=\ee^{-v/2}f_v\).
Now the trace norm is \(|\rho(v)|\|P_0 f_v^\circ\|_2^2\)
and \(|\rho(v)|\le C_l p^{-2}\ee^{-s_-/2}\).
For \(s\ge0\) integrate the square of \(f_v^\circ\) using
\(G\ge1\) to obtain \(C p^{-4}\ee^{-\beta s}/\beta\);
here \(1/\beta\le p^{-4}\).
For \(s<0\) put \(D(x)=\ee^{-\beta x/2}/\sqrt{G(x)}\).
We have \(f_v^\circ(x)=D(x)/(1+\ee^{v-x})\) and
\[
 D(x)^2\le C_{\eps,l}
 \begin{cases}
  \ee^{(\theta-1/2)x},&x<0,\\
  \ee^{-\beta x},&x\ge0 .
 \end{cases}
\]
For \(\theta\le1/2\) split the integral at \(x=s\) and \(x=0\).
On \(x<s\) the extra squared factor is at most
\(Cp^{-4}\ee^{2(x-s)}\). The total is bounded by
\(C_{\eps,l} p^{-4}(1+|s|)\ee^{(\theta-1/2)s}\).
If \(\theta\le1/4\), the factor \(1+|s|\) can be removed by
integration using \(\theta-1/2\le-1/4\). This distinction
keeps the estimate uniform for arbitrarily small \(\theta\).

For \(\theta>1/2\) subtract \eqref{e:remove} from \(f_v^\circ\)
before applying \(P_0\). On \(x\ge s\) the difference is
bounded by \(Cp^{-2}D(x)\ee^{s-x}\). On \([-A_0,s]\) use
\(Cp^{-2}D(x)\), and below \(-A_0\) retain the original
bound \(Cp^{-2}D(x)\ee^{x-s}\).
The squared integral is at most
\(C_{\eps,l} p^{-4}(1+A_0)\ee^{(\theta-1/2)s}\).
Since \(A_0=O(H)\) for \(\theta>1/4\), this proves
\eqref{e:strip}.

For \(\chi=1\) the integrals of the trace norm on the real
tails are bounded by
\[
 C_{\eps,l} p^{-C}
      (\ee^{-\theta A_0}/\theta+\ee^{-\beta B_0}/\beta).
\]
We detail the left tail when \(\theta>1/2\). For \(s<-A_0\)
put \(\alpha=\theta-1/2\). After subtraction of
\eqref{e:remove}, on \(x<s\) integrate
\(C_{\eps,l}\ee^{\alpha x+2(x-s)}\), on \([s,-A_0]\)
use \(C_{\eps,l}\ee^{-\alpha A_0}\), and above \(-A_0\)
integrate \(D(x)^2\ee^{2(s-x)}\).
The total squared norm is bounded by
\(C_{\eps,l}(1+|s+A_0|)\ee^{-\alpha A_0}\).
Integrate against \(\rho(s)\le C_l\ee^{s/2}\).
The other real tails follow from the preceding estimates at \(u=0\).

In the rectangle \(2\pi h_*\,\re\Phi'(s+iu)\ge H-V_0(s)-\log2>0\)
by the triangle inequality in each logarithm.
Thus \(\im\Phi(s+iu)\) has the sign of \(u\) off the real
axis. The residue formula gives
\[
 \sum_i\omega_i F(v_i)
     =\frac1{2i}\oint F(v)\cot(\pi\Phi(v))\dd v
\]
on the positively oriented boundary. Replacing the cotangent
by \(-i\sign(\im v)\) gives \(\int_{-A_0}^{B_0}F(s)\dd s\)
by closing each half separately. On the horizontal edges
the difference is at most \(C\exp(-2\pi|\im\Phi|)
\le C\exp(-H+V_0(s))\). On the vertical edges it is bounded.
Near their real points the half-integer real part changes by
\(O(u^2)\) for small \(u\), and farther away
\(|\im\Phi|\gtrsim L_p|u|\).
Use \eqref{e:strip}, the real-tail bounds and
\(A_0+B_0=O(H/(\theta\beta))\). The integrals converge in
trace norm and \(\log(1+H)=O(L_p)\), proving the lemma.
\end{proof}

\subsection{Interpolation at the last nodes}
The operator norm error alone is too large near the last
retained eigenvalue. We use a lower bound on all \(N\)
eigenvalues of the discrete operator.

\begin{lem}\label{l:last}
We have \(\lambda_N(B_d)\ge\exp(-H-C_{\eps,l}L_p)\).
\end{lem}
\begin{proof}
The sampling operator with rows
\[
 f\ \longmapsto\ \ell_i\big(k*(l_2 f)\big)(v_i),
 \qquad \ell_i=\sqrt{\omega_i}\,l_1(v_i),
\]
has squared singular values \(\lambda_i(B_d)\).
We use finite Blaschke products for a strip. Such products
are standard in analytic interpolation, as in
\cite[Section~2]{tos}. We multiply them by a Gaussian to
localize the columns of the inverse. Consider the cardinal
functions
\[
 L_i(z)=\ee^{-(z-v_i)^2/2}
      \prod_{j\ne i}\frac{\tanh((z-v_j)/4)}
                            {\tanh((v_i-v_j)/4)} .
\]
Each numerator in the product has modulus one on
\(\im z=\pm\pi\). On either side of a node the number of
other nodes up to a distance \(d\) is at most the integral
of \(\Phi'\) on that side out to distance \(d\), stopped
at the endpoint. This follows by counting integers in the
phase coordinate starting from an integer. Hence, by layer
integration of the decreasing function \(\log\coth(u/4)\)
for \(u>0\),
\begin{align*}
 \sum_{j\ne i}\log\coth(|v_i-v_j|/4)
 &\le\int_{-A_0}^{B_0}\log\coth(|v_i-v|/4)\Phi'(v)\dd v\\
 &\le\pi^2\Phi'(v_i)+C\le(H-V_0(v_i))/2+C .
\end{align*}
Here \(\Phi'\) is uniformly Lipschitz, the first absolute
moment of the kernel is finite and its integral on the line
is \(\pi^2\), by expanding the logarithm in odd powers of
\(\ee^{-|v|/2}\). The last step uses \(p^2H=O(pL_p)\).

A right inverse has columns
\[
 b_i(x)=\frac{L_i(x+i\pi)+L_i(x-i\pi)}{2\pi\ell_i l_2(x)}.
\]
Indeed \(\widehat k(\xi)=\pi/\cosh(\pi\xi)\), and
\(L_i(v_j)=\id_{i=j}\). Fourier translation is justified by
Gaussian decay in the strip, which contains no poles.
The density bounds and \(w_i^\circ:=\ell_i^2 l_2(v_i)^2
=\omega_i W(v_i)\) give
\(w_i^\circ\ge\exp(-V_0(v_i)-C_{\eps,l}L_p)\).
Use \(\omega_i\gtrsim1/H\), \(b_p B_0\le pH=O(L_p)\)
and \(b_p\ge p^5\) when \(\chi=1\).
For \(\chi=b_p\) the density factor \(b_p\) cancels and
\(W(v)\gtrsim_l\ee^{(\theta-b_p)v}\) at \(v<0\).
Since \(\log l_2\) has bounded slope, this gives
\[
 |b_i(x)|\le\exp(H/2+C_{\eps,l}L_p)\ee^{-(x-v_i)^2/4}.
\]
Each unit interval contains \(O(1+H)\) nodes. The Schur bound
on the operator with columns \(b_i\) is therefore at most
\(\exp(H/2+C'_{\eps,l}L_p)\), which proves the assertion.
\end{proof}

\subsection{Preserving the prefix}
We now prove
\begin{equation}\label{e:keep}
 \tr B_d^q\ \ge\ \sum_{i\le n}\lambda_i^q-o(q\mathcal V_p).
\end{equation}
Let \(\mu_i,\nu_i\) be the ordered eigenvalues of
\(P_0 B_c P_0\) and \(B_d\), respectively. Interlacing
gives \(\mu_i\ge\lambda_{i+1}\) and
\[
 \sum_i(\mu_i-\nu_i)_+\le\|P_0(B_c-B_d)P_0\|_1 .
\]
Indeed bound the first compression in positive order by the
second plus the positive part of their difference and sum
the increases of its eigenvalues.
The loss on compressing the first \(n\) terms telescopes to
at most \(\lambda_1^q-\lambda_{n+1}^q\).
For \(\chi=1\) use \(\lambda_1\le\cl^{-1}\), and for
\(\chi=b_p\) use the bounded multiplier \(W\) and bounded
convolution. By \eqref{e:rough} the loss is at most
\[
 C_{\eps,l}q\left((\theta\beta)^{-q}
      (1+|\log(\theta\beta)|)+R+L_p\right)=o(q\mathcal V_p).
\]
This estimate keeps the last term of the telescoping sum.

Take \(u=\exp(-H+C_1 L_p)\), with \(C_1\) larger by at least
two than the constant in Lemma~\ref{l:quad}. By
Lemma~\ref{l:last} all \(\nu_i,\ i\le n\), are at least
\(v=\exp(-H-C_2 L_p)\) for some \(C_2>0\).
For \(\mu_i\ge u\), monotonicity of secant slopes of a
concave function gives
\[
 (\mu_i^q-\nu_i^q)_+
 \le\frac{u^q-v^q}{u-v}(\mu_i-\nu_i)_+
 \le 2q u^{q-1}\log(u/v)(\mu_i-\nu_i)_+ .
\]
Their sum is \(o(q\mathcal V_p)\) by Lemma~\ref{l:quad}.
Among \(i\le n\) there are at most
\(O_{\eps,l}(L_p^2/(\theta\beta p))\) other indices.
Indeed by \eqref{e:rough} they require
\(2\pi\sqrt{\theta\beta(i+1)}\ge R-C_{\eps,l,C_1}L_p\).
Subtract the square of this threshold from \(R^2\), using
\(R\le2L_p/p\). Each remaining loss is at most
\(u^q-v^q=O_{\eps,l}(qL_p)\).
Their total is \(O_{\eps,l}(qp L_p^3\mathcal V_p)\).
This proves \eqref{e:keep}.

\begin{proof}[Proof of Theorem~\ref{t:dim}]
Use the unit vector with entries \(\sqrt{p_i/Z_d}\).
If \(\chi=1\) take \(B=\diag(\ee^{v_i})\). The squared
multiplier relating the actual rows of \eqref{e:T} to the
sampled rows in Lemma~\ref{l:last} is
\[
  \frac{G(x)}{Z_d+\sum_i p_i/(\ee^{v_i}+\ee^x)}\ge1-o(1)
\]
by \eqref{e:discG}. Integrating rank-one forms in \(x\)
therefore bounds the actual \(N\)-by-\(N\) Gram matrix
below by \(1-o(1)\) times the sampled one.

If \(\chi=b_p\), take \(B=\diag(\ee^{v_i+2H})\).
Since \(A_0\le(1+o(1))H\), the smallest eigenvalue of \(B\)
tends to infinity. Thus the resolvent denominator in
\eqref{e:T} is at most \(1+o(1)\) uniformly on the real line.
Dropping it from the integral gives the derivative as a lower
bound up to the factor \(1-o(1)\). Its matrix is obtained
from \eqref{e:symbol} by using the log spectral points \(v_i\)
and the scalar factor \(\ee^{-2\beta H}=1-o(1)\).
Use
\[
 \sigma_\theta(\xi)\ge
        \cl\frac{\pi^2}{\cosh^2(\pi\xi)},
\]
by \eqref{e:symbol}. The right hand side is the Fourier
transform of \(\cl(k*k)\). Hence the derivative dominates
the row Gram matrix for \(B_d\) times
\(\cl b_p\ee^{-2\beta H}/Z_d\), which is at least
\((1-o(1))\cl b_p\) by \eqref{e:discG}. This justifies the
second model in \eqref{e:weights}.

In both cases the \(q\)th power of the relative factor
is \(1+o(q)\) for the lower bound. Equations
\eqref{e:prefix} and \eqref{e:keep} prove the lower estimate
in \eqref{e:targetfinite} for rank one on letting
\(\eps\to0,\ l\to\infty\).
Together with the upper estimate this proves
\eqref{e:targetfinite} for the positive rank-one supremum.
Since \(F\) is bounded away from zero and \(qD_p^2=o(1)\),
taking the \(q\)th root gives \eqref{e:entropyconstant} by
\eqref{e:sharp}. In terms of the normalized power mean
the equivalent just proved is
\begin{equation}\label{e:meanfinite}
 4\pi^2\cl\pi^{-\beta}(\beta q)^\theta
        \ee^{-\theta\mathfrak h_t}\,
        \left(2F_t/t^2\right)^{1/q}.
\end{equation}

For arbitrary \(r\), take \(r\) blocks of orders
\(\lfloor m/r\rfloor\) or \(\lceil m/r\rceil\) summing to \(m\).
The new \(R\)'s differ from \(R\) by \(O(1/R)\), so the same
equivalent \eqref{e:meanfinite} holds in every block, with
the original \(R\). Indeed
\[
 2F_t/t^2=2\int_0^1 y\ee^{-ty}\dd y
\]
has a log derivative of absolute value at most one.
The change in \(t\) is \(O(q/R)\), and the entropy changes
by \(o(1)\). To see the latter at zero use the rescaled
densities \(t\varrho_t(t y)\) on \([0,1]\), converging
uniformly to \(2(1-y)\). Their entropies are
\(\mathfrak h_t-\log t\), and the change in \(\log t\)
is \(O(1/R^2)\). Away from zero use continuity up to
infinity by dominated convergence. The block means bound
the combined mean on both sides. This proves the lower bound
and \eqref{e:entropyconstant} in the stated range for \(\Mq(m)\)
and for the prefix supremum in arbitrary dimension.

Write \(L=\log(1/q)\). For \(t\ge2L\) both sides of
\eqref{e:entropyconstant} tend to one uniformly
by monotonicity of the optimum and
\((1+2L)\ee^{-2L}=o(q)\). At \(t=L+\log L+z+o(1)\)
with finite \(z\), we have \(F_t=1-q\ee^{-z}+o(q)\).
This proves \eqref{e:gumbel}. Its infinite endpoints follow
by comparison with every finite \(z\), including when \(R\)
stays bounded. The strict increase of the limiting curve gives
the minimal dimension formula, since rounding the dimension
changes \(t_m\) by \(o(1)\) in this range.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{c:det}]
For each fixed \(m,r,\theta\) the normalized power mean of
the first \(m\) singular values tends uniformly to their
geometric mean. Indeed these vectors lie in a compact cube
by \eqref{e:defect}. Apply monotone convergence of the means
and Dini's theorem, including at vectors with zero entries.
For any sequence with \(R\to\infty\) take \(q\downarrow0\)
sufficiently fast at each index to approximate the two
geometric suprema to relative error \(o(1)\), and ensure
\(qR^2\to0\). The suprema are positive by
Theorem~\ref{t:price} for the prefix, and in dimension \(m\)
by the construction above or the linear independence of
resolvents at distinct positive points in \eqref{e:T}.
Use \eqref{e:meanfinite} and
\[
 \log(2F_t/t^2)=-2t/3+O(t^2),\qquad
 \mathfrak h_t-\log t\longrightarrow\tfrac12-\log2 .
\]
The second limit is the entropy of \(2(1-y)\) on \([0,1]\).
This proves \eqref{e:det}. In the square-root case take the
geometric mean in the individual equivalent in the proof of
Corollary~\ref{c:gap}. For \(n=m/r\to\infty\), the mean of
\(\sqrt{\lceil j/r\rceil}\) over \(1\le j\le m\) is
\(2\sqrt n/3+O(n^{-1/2})\), and that of
\(\log\lceil j/r\rceil\) is \(\log n-1+o(1)\), by integration.
The resulting separate bound is equivalent to
\(4\sqrt2\, \ee^{1/4} n^{-1/4}\ee^{-2\pi\sqrt n/3}\).
\end{proof}

\begin{ex}[A finite check of the projection]\label{x:test}
As a separate test of Lemma~\ref{l:quad}, use the density
in \eqref{e:rho} with \(d=0.08,\ \eps=0.037\) and take
\(\theta=0.81\). Use \eqref{e:phi} with \(H=54\),
\(h_*=\pi(1-(\log H)^{-2})\) and the first half-integer phase on moving
from each point \(H-V_0=8\) toward the origin as the endpoint. This gives 500 nodes. Use the first model of \eqref{e:weights}. Evaluate the kernels of \(B_c\)
and \(B_d\) at the ten coordinates
\[
 -A_0-3,\ -A_0+1,\ -A_0/2,\ -4,\ -0.4,\ 0.1,\ 3.2,\
      B_0/2,\ B_0-1,\ B_0+2 .
\]
In \(B_c(x,y)\) the integral of the two resolvents is the
divided difference \((G(x)-G(y))/(\ee^y-\ee^x)\) with its
continuous diagonal value. The natural logarithm of the
Frobenius norm of the sampled difference is about \(-29.15\).
Compressing this matrix off the sampled vector in
\eqref{e:remove} gives about \(-45.28\). These values use
74 decimal digits of working precision and concern only the
ten-point test.
\end{ex}

\begin{ex}[An independent check at the square root]\label{x:cost}
For \(t=\pi q\sqrt n\) put
\[
 y_i=\pi q\sqrt i,\qquad
 h_i=\exp\left(-\pi\sqrt i+
     \frac1{2y_i}\int_0^{y_i}\log\varrho_t(y)\dd y\right),
       \qquad 1\le i\le n.
\]
The logarithmic singularity at \(t\) is integrable and these
targets are strictly decreasing. We use them to test the
entropy factor by the exact inverse formula of
\cite[Proposition~2.1]{h68}. With
\[
 L_i=\prod_{j\ne i}\frac{h_i+h_j}{|h_i-h_j|},\qquad
 D=\sum_{i,j=1}^n\frac{2(h_i h_j)^{3/2}L_i L_j}{h_i+h_j},
\]
there is a positive update of norm one whose square-root
difference has spectrum \(h_i/\sqrt D\).
For \(t>0\) the table gives the quasi-norm of this example
divided by the equivalent from \eqref{e:sharp} and \eqref{e:entropyconstant},
\[
 \sqrt{8\pi q}\,\ee^{-\mathfrak h_t/2}
           \big(2F_t/(\pi^2q^2)\big)^{1/q}.
\]
\begin{center}
\begin{tabular}{crrrr}
\toprule
 \(t\) & \(n=100\) & \(400\) & \(1600\) & \(6400\)\\
\midrule
 \(0\)&0.981952&0.984777&0.990682&0.994855\\
 \(1\)&0.970328&0.979096&0.987913&0.993506\\
 \(2\)&0.956996&0.972402&0.984565&0.991841\\
 \(4\)&0.927755&0.956946&0.976513&0.987724\\
\bottomrule
\end{tabular}
\end{center}
The row at \(t=0\) tests the geometric mean. Set
\(z_i=\sqrt{i/n}\) and use the targets
\[
 h_i=\exp\left(-\pi\sqrt i+\frac1{2z_i}
                     \int_0^{z_i}\log(2(1-y))\dd y\right).
\]
Use the geometric mean of \(h_i/\sqrt D\) relative to
\(4\ee^{-1/4}n^{-1/4}\ee^{-2\pi\sqrt n/3}\).
At \(n=17\) the geometric mean obtained directly from the
determinant of the square-root difference is
\(0.000284421044175\ldots\).
These are numerical values for prescribed spectra.
The optimality of this particular choice of nodes is a
separate question.
\end{ex}

\section{The spectra of near maximizers}\label{s:laws}

We prove Theorem~\ref{t:laws}. Take \(\theta\) fixed and
\(r=1,\ Q=L_c=I,\ \|u\|=1\) in the upper bound, and first
suppose \(B>0\). The measure \(\nu\) in \eqref{e:masses}
is the pushforward of the probability \(\mu\) by the logarithm.

\subsection{The allocation on the positive half-line}
We make precise the saturation required in \eqref{e:twoholders}.
Put
\[
 U_-=\frac{2^a\ee^{a^2J^2/4}}{\pi(1-a)}+\delta,\qquad
 U_+=1+\delta,\qquad f=m_++\Delta\quad(x\ge0),\qquad
 z_d(x)=d\ee^{-dx}.
\]
For \(q\le1/2\) we have the strengthened bound
\begin{equation}\label{e:hell}
 \int_0^\infty \ee^{-bx} f(x)^q\dd x
 \le d^{q-1}M_+^q\left(1-q\int_0^\infty
          \left(\sqrt{f/M_+}-\sqrt{z_d}\right)^2\dd x\right).
\end{equation}
Indeed \(1-q+qv-v^q\ge q(1-\sqrt v)^2\) by the weighted
arithmetic--geometric mean inequality. Apply it to
\(v=f/(M_+z_d)\) and integrate against \(z_d\).

For \(J\ge1,\ 0<\delta<1/4\), the bounds
\eqref{e:cancel}, \eqref{e:twoholders} and \eqref{e:hell} imply
\begin{equation}\label{e:sat}
 \limsup_{q\downarrow0}
 \left(U_--M_-+U_+-M_+
    +\int_0^\infty(\sqrt{f/M_+}-\sqrt{z_d})^2\dd x\right)
          \le C_\theta(J^{-2}+\delta).
\end{equation}
Here is the subtraction in detail. For a near maximizer
\(\|Y\|_q^q/\Nq=1+o(q)\).
In the finite window it is \(1-q\ee^{-z}+o(q)\), with exactly
this loss already deducted in \eqref{e:loss}.
The upper estimate using \(U_\pm\) has additional relative
error at most \(q(C(J^{-2}+\delta)+o(1))\) as in
\eqref{e:upperq}. In the difference use
\(U_\pm^q-M_\pm^q\ge q U_\pm^{q-1}(U_\pm-M_\pm)\).
Both \(U_\pm\) stay bounded above and away from zero as
\(q\to0\) with \(J\) fixed, \(M_+\ge\delta\), and the
fractions of \(S\) from \(1/a\) and \(d^{q-1}\) tend to
\(\beta\) and \(\theta\). Dividing the difference by \(q\)
gives \eqref{e:sat}.

On the whole line the probability \(g_J^2*\nu\) dominates
\(m_+\id_{[0,\infty)}\) pointwise, with mass difference
\(U_+-M_+\). By Cauchy--Schwarz, \eqref{e:sat} places
\(g_J^2*\nu\) within \(O_\theta(J^{-1}+\sqrt\delta)\) in
limiting \(L^1\) distance of \(z_d\id_{[0,\infty)}\).
Under scaling by \(b\) the Gaussian tends to a point mass
for fixed \(J\), and \(b/d=1-q\). Testing with bounded
Lipschitz functions, then taking \(J\to\infty,\ \delta\to0\),
gives the mean-one exponential law. Its distribution is
continuous, including at zero. This proves \eqref{e:law1}.

\subsection{Saturation of the negative moment}
By \eqref{e:sat}, \eqref{e:amass} and the full Gaussian moment,
\[
 M_--\delta\le a\ee^{a^2J^2/4}\int\ee^{av-v-W(v)}\dd\nu(v).
\]
The integral on the right is independent of the window width.
Letting the auxiliary parameters tend to their limits in the
lower estimate from \eqref{e:sat} and using \eqref{e:mellin}
on the other side gives
\begin{equation}\label{e:bothone}
 \pi a\int\ee^{av-v-W(v)}\dd\nu(v)\longrightarrow1,\qquad
 a\int_\R \ee^{at}(1-G(t)^{-1})\dd t\longrightarrow1.
\end{equation}
The contribution of \(t>0\) in the second integral, including
\(a\), is \(O(a)\).

Set \(J_a(t)=(1/2-a)t+\log G(t)\), and introduce the measure
\begin{equation}\label{e:Gamma}
 \dd\Gamma(v,t)=\pi a\,\ee^{-v/2}\dd\nu(v)
             P(v-t)\ee^{-J_a(t)}\dd t .
\end{equation}
Its \(t\)-marginal is \(a\ee^{at}(1-G(t)^{-1})\dd t\).
By \eqref{e:bothone} this marginal differs in total variation
by \(o(1)\) from \(a\ee^{at}\id_{t<0}\dd t\).
Let \(\Gamma_1\) be the \(v\)-marginal. Given \(v\), let
\(P_v\) denote the probability with density \(P(v-t)\) and
\(Q_v\) the conditional law in \eqref{e:Gamma}. Thus
\(Q_v\) is proportional to \(\ee^{-J_a}P_v\). The relative
entropy is
\[
 H_v=\int\log\left(\frac{\dd P_v}{\dd Q_v}\right)\dd P_v
     =\log\int\ee^{-J_a}\dd P_v+\int J_a\dd P_v .
\]
The first quantity in \eqref{e:bothone} is exactly
\(\int\ee^{-H_v}\dd\Gamma_1(v)\), and the second is
\(\int\dd\Gamma_1\). Hence \(H_v\to0\) in \(\Gamma_1\)-measure.
The total variation distance of \(Q_v\) and \(P_v\) also
tends to zero in that measure. Indeed
\(\int\sqrt{\dd Q_v/\dd P_v}\dd P_v\ge\ee^{-H_v/2}\)
by Jensen, and Cauchy--Schwarz applies.

The first two derivatives of \(J_a\) are bounded absolutely,
by differentiating \eqref{e:G}. For every fixed \(R>0\),
\begin{equation}\label{e:flat}
 \sup_{|t-v|\le R}|J_a'(t)|\longrightarrow0
                      \quad\text{in }\Gamma_1\text{-measure}.
\end{equation}
Otherwise take a sequence of centers where the total variation
distance tends to zero and the supremum stays bounded below.
On \([-R-1,R+1]\) the translates \(J_a(v+\cdot)-J_a(v)\)
admit a subsequence converging in \(C^1\). The ratios of the
two conditional densities converge to one in \(L^1(P_v)\).
The normalizing constants on translating are bounded above
and below, as follows by integrating over this interval.
Thus the limit function is constant there, a contradiction.

Since the tails of \(P_v\) about \(v\) are uniformly small
for large \(R\), the same is true on average for \(Q_v\).
Integrating \eqref{e:flat}, using the derivative bound and
the marginal of \(\Gamma\), gives
\begin{equation}\label{e:derlimit}
 a\int_{-\infty}^0\ee^{at}|J_a'(t)|\dd t\longrightarrow0 .
\end{equation}

\subsection{The local law and the small eigenvalues}
For random \(x\) as in \eqref{e:arcs}, \(G(x)^{-1}\to0\)
in probability by \eqref{e:bothone}. For fixed \(R\),
\eqref{e:derlimit} also gives
\[
 \sup_{|u|\le R}|J_a(x+u)-J_a(x)|\longrightarrow0
                                   \quad\text{in probability}.
\]
Indeed the expectation is at most the integral of the absolute
derivative over translated windows, bounded by \(2R\ee^{aR}\)
times the integral in \eqref{e:derlimit} plus \(O_R(a)\).
For each \(s>0\) we obtain
\begin{equation}\label{e:stieltjes}
 \int_0^1\frac{\dd\eta_x(y)}{1+(s-1)y}
       =\frac{G(x+\log s)-1}{G(x)-1}\longrightarrow s^{-1/2}
                                      \quad\text{in probability}.
\end{equation}
This is the transform of the arcsine probability, by the
substitution \(y=\sin^2 v\). The transforms for rational
\(s>0\) determine a probability on \([0,1]\) by continuity
and expansion about 1. From every subsequence we can take a
further subsequence with convergence almost surely on this
countable set, realizing the centers by \(x=(\log U)/a\)
for a common uniform \(U\) on \((0,1)\). Compactness now proves
the claimed weak convergence in probability. For instance,
for every fixed \(w>0\),
\[
 \frac{\mu([0,w\ee^x])}{\ee^x(G(x)-1)}
 =\int_{[1/(1+w),1]}\frac{\dd\eta_x(y)}{y}
       \longrightarrow\frac{2\sqrt w}{\pi}
                                      \quad\text{in probability}.
\]

On the longer scale \eqref{e:derlimit} implies
\(a\log G(-t/a)\to t/2\) uniformly for \(0\le t\le R\),
since \(G(0)\le2\) and \(\ee^{au}\ge\ee^{-R}\) on
\([-R/a,0]\). For \(0<y'<y\), integration of the two
resolvents gives
\[
 y'\big(G(\log y')-2G(\log y)\big)
       \le \mu([0,y])\le 2y G(\log y).
\]
Take \(y=\ee^{-t/a}\), \(y'=\ee^{-(t+\delta)/a}\).
For fixed \(\delta>0\) the first \(G\) in the lower bound
dominates the second exponentially on every compact interval
of positive \(t\). Taking scaled logarithms and then
\(\delta\downarrow0\) proves \eqref{e:law2}.

Zero eigenvalues are allowed. Shift \(B\) by a scalar
\(\tau_q I\), with \(0<\tau_q\le\ee^{-1/q^2}\) small enough
to preserve the near-maximizing property by continuity.
The limiting positive tail transfers by squeezing at
\(t\pm\delta\) for \(t>0\), then by monotonicity at zero.
The same squeeze gives \eqref{e:law2}. At every \(x\) the
shift multiplies \(G(x)-1\) by a factor between
\((1+\tau_q\ee^{-x})^{-1}\) and 1. For the random centers
\(\tau_q\ee^{-x}\to0\) in probability. Thus \eqref{e:stieltjes}
transfers to the original matrix.

\subsection{Why these laws do not suffice}
In \eqref{e:rho} take \(\eps=\sqrt q\) for small \(q\), and
sample on a uniform mesh of step \(q^{1/4}\) on
\([-L/q,L/q]\), with \(L=\log(1/q)\). Give each point mass
proportional to the density and normalize. The dimension is
\(O(Lq^{-5/4})\), so Theorem~\ref{t:dim} gives a quasi-norm
ratio tending to zero.

For completeness, the mesh weights times the step agree with
the cell integrals up to relative \(o(1)\) by the log slope
bound. Both omitted tails have vanishing mass. On the positive
side the exponential part has rate \(d\), with \(b/d\to1\),
and total mass tending to one. On the negative side at
\(v=-t/a\), uniformly on compact intervals of positive \(t\),
the density is comparable to \(\sqrt q\,\ee^{v/2}\) throughout
the retained portion to the left. Integrating over one unit
interval already gives a matching lower bound. This proves
\eqref{e:law1} and \eqref{e:law2} for the example.
For \(t\) in the same compact sets and \(u\) bounded,
\eqref{e:Gc} is asymptotic at \(v+u\) to
\(\pi\sqrt q\,\ee^{-(v+u)/2}\).
This equivalent holds also for the discrete denominator.
The cell comparison applies to the integrand in \(G-1\),
the right tail costs at most \(\ee^{-L/q}\), and the left
tail costs \(O(\ee^{-v-u-L/(2q)})\). The scaled depth
\(-ax\) has an exponential distribution, so these compact
sets cover arbitrarily high probability. Hence
\eqref{e:stieltjes} holds and the arcsine law follows as well.
This completes the proof of Theorem~\ref{t:laws}.

\section{Simultaneous optimization of the exponents}\label{s:rates}

We prove Theorem~\ref{t:rates}. In this section
\(t=t_m\to T\in[0,\infty]\) with \(R\to\infty\), allowing
\(R=t=\infty\). We treat both the dimension limit and the
unrestricted prefix problem. In the latter, all power sums
in this section are taken on the first \(m\) singular values.
The rates will range in any fixed compact subinterval of
\((0,\infty)\) containing \(\Lambda\) and the extra rate
\(\nu\) under consideration. We may first take \(A,B>0\).
A common shift preserves the defect. For each finite input
with \(Y\ne0\) the change of every log efficiency can be made
at most \(q\) by continuity of the numerator in \eqref{e:eff}
on the compact interval. At \(Y=0\) take all log efficiencies
to be \(-\infty\).

\subsection{A common estimate for different rates}
In this section \(p=\lambda q\) is the output exponent.
Write \(a=\theta q,\ b=\beta q,\ L=\log(1/q)\).
Use the auxiliary scales
\[
 k=\max(q,1/R),\qquad k_\lambda=\max(p,1/R)\asymp k ,
\]
with \(1/R=0\) for \(R=\infty\). Put
\begin{align*}
 V_p^\circ&=\frac1{2\pi^2\theta\beta p^2},\qquad
 C_\lambda^\circ=-\beta\log\pi+
        \theta\big(\log(\beta p)-\mathfrak h_{\lambda t}\big),\\
 \ell_\lambda&=\frac1p\left(
     \frac{\|Y/(4\pi^2\cl)\|_p^p}{r V_p^\circ F_{\lambda t}}-1
                     \right)-C_\lambda^\circ .
\end{align*}
By Theorems~\ref{t:q} and \ref{t:dim},
\begin{equation}\label{e:affine}
 \log E_q(\lambda)\le\ell_\lambda+o(1),
\end{equation}
uniformly. Indeed \(C_\lambda^\circ=O_\theta(1+L)\), also
when \(t\to0\), by the entropy limit in the proof of
Corollary~\ref{c:det}. Equality holds up to \(o(1)\) whenever
\(\ell_\lambda\) is bounded, by Taylor expansion and
\(q(1+L)^2\to0\).

For fixed \(J,\delta,L_0\) use the same packets for every rate.
For each column set, on \(y\ge0\),
\[
 h_-(y)=\pi(m_-(-y/a)+\delta),\qquad
 h_+(y)=\big(m_+(y/b)+\Delta(y/b)\big)/b.
\]
We use the negative-side value at zero by continuity.
Equations \eqref{e:negcut} and \eqref{e:amass} give
\begin{equation}\label{e:commonmass}
 \int f_{\lambda,t} h_-\le1+\pi\delta+o(1),\qquad
 \int h_+\le1+\delta.
\end{equation}
Write brackets for the average over the \(r\) columns.
With \(B_J=(1+\delta)\ee^{\pi^2/J^2}\) define the residual
\begin{equation}\label{e:resgap}
 R_\lambda=\ell_\lambda-\log B_J
      -\beta\left\langle\int f_{\lambda,t}\log h_-\right\rangle
      -\theta\left\langle\int f_{\lambda,t}
                            \log\frac{h_+}{f_{\lambda,t}}\right\rangle .
\end{equation}
In any integral involving a log ratio we integrate only where
the density multiplying it is positive.

\begin{lem}[Comparison of residuals]\label{l:compare}
Uniformly in the inputs, \(R_\lambda\le o(1)\).
If \(T<\infty\), or if \(T=\infty\) and \(\nu\ge\lambda\),
there is an \(\alpha>0\), independent of \(q\) and the inputs,
such that
\begin{equation}\label{e:compgap}
 R_\lambda-\alpha\frac{\lambda F_{\nu t}}{\nu F_{\lambda t}}
                           R_\nu\le o(1).
\end{equation}
The same \(\alpha\) works throughout the specified compact
range of rates, subject to the indicated order when \(T=\infty\).
\end{lem}
\begin{proof}
For the first estimate use \eqref{e:cutframe_aux} and
\eqref{e:psicut} at exponent \(p\) and scale \(k_\lambda\),
stopping before Jensen on the spatial integrals. The spatial
variable in \eqref{e:psicut} is now \(k_\lambda y/q\).
The density \(g\) there transforms to \(f_{\lambda,t}\)
by this change of variable. It gives \eqref{e:commonmass}
as well. On the negative side the logarithm of the mass is
\(\log h_--\log\pi\), and on the positive side it is
\(\log b+\log h_+\). Use
\(\int f_{\lambda,t}\log f_{\lambda,t}
=\log\lambda-\mathfrak h_{\lambda t}\).
This gives \(R_\lambda\le o(1)\) after division by
\[
 N_\lambda=p V_p^\circ F_{\lambda t}
                       \asymp_\theta q/k^2
\]
per column. The scale comparison follows from
\eqref{e:scaled}. The upper estimates in the packet range
apply for all \(t\), since the only factors involving large
\(U\) are bounded by a polynomial in \(U\) times \(\ee^{-U}\).
At \(t=\infty\) the cutoff is zero, \(\Psi(v)=v^p\)
at exponent and scale \(p\), and the dimension term is absent.

Now set \(s=\nu q\). Denote the cut integral of
Section~\ref{s:cut} at exponent \(p\) by \(H_{p,\gamma}\).
Both exponents use
\(\gamma=\ee^{-\lambda t/p}=\ee^{-\nu t/s}=\ee^{-t/q}\),
with \(\gamma=0\) for \(t=\infty\).
First we check the scalar dimension term. For \(\gamma>0\),
\begin{align*}
 G_p(u)&=\gamma^p+H_{p,\gamma}(u)-u^p\\
 &=\gamma^p\left(1-\frac{c_p}{p}
     +\frac{c_p}{p}\int_0^1
           \frac{v}{u/\gamma+v}\,p v^{p-1}\dd v\right).
\end{align*}
We have \(G_s(u)\le C G_p(u)\) uniformly. In fact
\(1-c_p/p\asymp p^2\) and
\(\gamma^{s-p}=\ee^{-(\nu-\lambda)t}\) is bounded in the
stated cases. If \(s\ge p\), compare the densities by
\(s v^{s-1}\le(s/p)p v^{p-1}\). If \(s<p\), the increasing
integrand has smaller mean at \(s\), as seen by writing
\(v=U^{1/s}\) or \(U^{1/p}\) for a uniform \(U\).
Hence for small fixed \(\alpha>0\),
\[
 u^p-\alpha u^s\le\gamma^p-\alpha\gamma^s+
             H_{p,\gamma}(u)-\alpha H_{s,\gamma}(u).
\]
Sum over the first \(m\) singular values, appending zeros.
When \(\gamma=0\) the scalar formula is an equality
without a dimension term.

On \(\gamma<z<1\) we may also ensure
\[
 c_p z^{p-1}-\alpha c_s z^{s-1}\ge0,
\]
by the same bound on the ratio. On \(z\ge1\) the absolute
integral of the two weights against \(u/(u+z)\) is at most
\(C q u\). Thus, at cost \(O_{J,\delta,\theta}(q)\) per column,
we may work on \((\gamma,1)\). For the actual traces use
\eqref{e:common}, \eqref{e:input} and
\(\tr K\le 2r\int V\). For the packet bounds use
\(\int U_i\dd x\,\dd\xi/(2\pi)\le C_{J,\delta,\theta}\)
from \eqref{e:U}. For the diagonal term use
\(\int D_0(x,x)V(x)\dd x=O_{J,L_0,\theta}(1)\).

Use the nonnegative weight on \((\gamma,1)\) throughout the
comparison of the eigenvalues in \eqref{e:common}, the
packet Jensen inequality and the tangent estimate for the
remainder. The projection uses the same leading subspace
at both rates. In the tangent estimate use
\(V^2/(V+z)^2\le V/(V+z)\) before integration and bound
the mixed term by the estimate at \(p\) alone, of size
\(O_\theta(q/k)=o(N_\lambda)\). After restoring the tails,
all remaining replacements in \eqref{e:cutframe_aux} have
absolute error \(o(N_\lambda)\) by \eqref{e:compareweight}
at the respective scales. In particular, for \(R(x,\xi)\)
in \eqref{e:U} use the sum of the separate increment errors.
The low band subtracts the difference of the two integrals
\[
 K_0\int_\R (V^p-\gamma^p)_+\dd x,\qquad
 \alpha K_0\int_\R(V^s-\gamma^s)_+\dd x
\]
up to \(o(N_\lambda)\), as required for cancellation.
The subsequent logarithmic expansions are equalities up to
\(o(N_\lambda)\) per column. Thus
\(N_\lambda R_\lambda-\alpha N_\nu R_\nu\le o(N_\lambda)\).
Since \(N_\nu/N_\lambda=\lambda F_{\nu t}/(\nu F_{\lambda t})\),
this proves \eqref{e:compgap}.
\end{proof}

\subsection{Weighted optima and common targets}
Use \eqref{e:affine} and the first assertion of
Lemma~\ref{l:compare}. In the positive-side integral of
\eqref{e:resgap} split the logarithm at \(g_{w,t}\).
Averaging in \(w\) gives
\[
 \int_\Lambda \log E_q(\lambda)\dd w(\lambda)
 \le \log B_J-\theta I_t(w)
 +\beta\left\langle\int g_{w,t}\log h_-\right\rangle
 +\theta\left\langle\int g_{w,t}\log\frac{h_+}{g_{w,t}}\right\rangle
 +o(1).
\]
The last two averages before their coefficients are at most
\(\log(1+\pi\delta+o(1))\) and \(\log(1+\delta)\) by
\eqref{e:commonmass}. The limit \(I_t(w)\to I_T(w)\) follows
by dominated convergence. Indeed for some \(c,C>0\) the
densities satisfy, for \(t\) bounded away from zero and
\(0\le y<t\),
\begin{equation}\label{e:densbounds}
 c\ee^{-C y}\min(1,t-y)\le f_{\lambda,t}(y)
       \le C\ee^{-c y}\min(1,t-y),
\end{equation}
by \eqref{e:profiles}. Thus the absolute log ratios are
bounded by \(C'(1+y)\) on the common support. This also
gives continuity in the rates. When \(t\to0\), instead use
\begin{equation}\label{e:collapsed}
 t f_{\lambda,t}(t y)=2(1-y)(1+O(t)),\qquad 0\le y\le1,
\end{equation}
uniformly over the rates by the mean value theorem. The
absolute log ratios on the common support are then \(O(t)\).
Let \(J\to\infty,\delta\to0\).
We have proved the upper bound in \eqref{e:geom}.

For any \(w\) we next construct common inputs attaining
\begin{equation}\label{e:recover}
 \log E_q(\lambda)\ge
       -\theta D(f_{\lambda,T}\Vert g_{w,T})-o(1)
\end{equation}
uniformly on the indicated compact interval of rates.
We can cap \(t_m\) at \(C L\) with \(C\min\lambda>2\),
rounding dimension down, even when \(m=\infty\).
Theorem~\ref{t:dim} shows that the change in every log optimum
is \(o(1)\), uniformly, since the lost fractions of the
power sums in the formula are \(o(q)\) and the entropies
tend to 1. As in Section~\ref{s:finite}, take the two adjacent block
orders totaling the capped dimension, and work first in a
single block. Write \(R=2\pi\sqrt{\theta\beta n}\),
\(t=qR\) in each block. The rounding estimate following
\eqref{e:meanfinite} is uniform on the rate interval.
Use \(k,k_\lambda\) for the resulting scales.

Let \(h_\lambda\) be \eqref{e:smooth} with
\(\alpha=\lambda q/k_\lambda,\ U=k_\lambda R\). Put
\[
 d_\lambda=k_\lambda/k,\qquad
 h^\circ(y)=\int_\Lambda d_\lambda h_\lambda(d_\lambda y)
                                       \dd w(\lambda).
\]
In \eqref{e:rhot} take \(b_p=\beta k\) and \(h=h^\circ\).
This common density is a probability on the positive half-line,
extended by the same formula to the left. For \(y\ge0\),
\[
 h^\circ(y)\ge(1-C'/l)(q/k) g_{w,t}((q/k)y)
\]
by \eqref{e:ht} and its construction. Indeed each rescaled
\(g\) in \eqref{e:scaled} is \((q/k)f_{\lambda,t}((q/k)y)\)
in the new variable.

Use the same measure and nodes at all rates. We verify
uniformity. The model is \(\chi=1\), since \(\theta\) is fixed.
The numbers \(d_\lambda\) lie in a fixed positive compact interval.
By integration of the log slope and strip bounds for each
member, \(h^\circ\) has bounded real log slope, and on a fixed
strip about the real line it has modulus at most
\(C_l\ee^{C|y|}\) on the left, \(C_l\ee^{-c\re y}\) on the right.
On the positive real axis it is at least \(c_l\ee^{-Cy}\).
Thus the negative lower bound for \(W\) is unchanged and
the positive slope used in \eqref{e:rough} is at most
\(\beta+C\beta k\).

The triangle in \eqref{e:phaselower} is the same at every
rate. In \eqref{e:phi} use scale \(k\) to choose \(H,h_*\)
and the nodes. Since \(k_\lambda\asymp k\),
\(kR=O(1+\log(1/k))\) after capping, and
\(\log(1/k_\lambda)-\log(1/k)=O(1)\), the strip, tail,
count and interpolation bounds of Section~\ref{s:finite}
apply with fixed modified constants. In particular
\eqref{e:keep} has error \(o(N_\lambda)\) at every rate.
For the integral in \eqref{e:prefix} the change from the
optimal positive logarithmic average, expressed in the
original coordinate \(y=\beta q x\), is now
\[
 \int f_{\lambda,t}(y)
        \log\frac{(k/q)h^\circ((k/q)y)}{f_{\lambda,t}(y)}\dd y
 \ge -D(f_{\lambda,t}\Vert g_{w,t})+\log(1-C'/l).
\]
Combining the blocks, taking roots and letting
\(\eps\to0,\ l\to\infty\) by a diagonal choice proves
\eqref{e:recover}. The convergence of the divergences is
uniform on compact rate intervals by
\eqref{e:densbounds}--\eqref{e:collapsed} and the
subsequence criterion. This proves \eqref{e:geom}.

The limiting log efficiency of any asymptotically optimal
sequence in \eqref{e:geom} at any extra rate \(\nu\) satisfies
\begin{equation}\label{e:oneupper}
 \limsup\log E_q(\nu)\le
              -\theta D(f_{\nu,T}\Vert g_{w,T}).
\end{equation}
Indeed, enlarge the compact set to include \(\nu\) and use
the upper bound in \eqref{e:geom} for
\((1-u)w+u\delta_\nu\). Subtract the contribution of \(w\),
divide by \(u\), and let \(u\downarrow0\).
The right derivative of \(I_T\) in this direction is
\(D(f_{\nu,T}\Vert g_{w,T})-I_T(w)\), by differentiating
the entropy of the mixture. At \(T=0\) all divergences vanish. At \(T>0\)
differentiation and weak continuity of \(I_T\) follow from
\eqref{e:densbounds},
using also the integrability of
\(\min(1,T-y)|\log\min(1,T-y)|\) at a finite right endpoint.
In particular \eqref{e:recover} attains the endpoint in
\eqref{e:oneupper} at every fixed extra rate in the construction.

Taking a weighted average of log ratios gives the upper bound
in \eqref{e:cap}. For the converse let \(w_*\) maximize
\(F(w)=\int\log\eta\,\dd w+\theta I_T(w)\).
Such a probability exists by weak continuity and compactness.
The same directional derivative at \(w_*\) gives
\[
 \log\eta(\lambda)+\theta D(f_{\lambda,T}\Vert g_{w_*,T})
                       \le F(w_*)\qquad(\lambda\in\Lambda).
\]
Now use \eqref{e:recover}. This proves \eqref{e:cap}.

For constant \(\eta\) and \(T>0\), every maximizing
probability has finite support. Indeed equality holds on its support by integration
and continuity. The function
\(\lambda\mapsto D(f_{\lambda,T}\Vert g_{w_*,T})\)
is real analytic for \(\lambda>0\). At \(T=\infty\) use
\(\log\lambda-1-\lambda\int_0^\infty
\ee^{-\lambda y}\log g_{w_*,\infty}(y)\dd y\).
At finite \(T\) cancel the common factor \(T-y\) in the log
ratio. The remaining density factors are strictly positive
on the closed interval after removal of this factor. They
extend analytically in \(\lambda\) locally with a common
choice of logarithm by compactness. In both cases the
divergence tends to infinity with \(\lambda\), since the
mixture is bounded and
\(\int f_{\lambda,T}\log f_{\lambda,T}
=\log\lambda-\mathfrak h_{\lambda T}\).
It cannot be constant on a set with an accumulation point
in \(\Lambda\).

\subsection{Which efficiencies are forced?}
Fix a sequence attaining the limit in \eqref{e:geom}.
Write \(o_*(1)\) for quantities whose absolute upper limits
as \(q\downarrow0\) tend to zero as \(J\to\infty,\delta\to0\),
with \(L_0\) fixed for each \(J\).
The proof of the upper bound in \eqref{e:geom} gives
\begin{align}
 \int_\Lambda |R_\lambda|\dd w(\lambda)&=o_*(1),\nonumber\\
 \left\langle\int g_{w,t}
 \left(|\log h_-|+\left|\log\frac{h_+}{g_{w,t}}\right|\right)
                                      \right\rangle&=o_*(1).
 \label{e:sharpH}
\end{align}
Here is a verification. Because \(R_\lambda\le o(1)\)
uniformly and \eqref{e:affine} is an upper estimate, the only
positive errors available to compensate a negative residual
or either negative log average in the upper bound are
\(o(1)+O_\theta(J^{-2}+\delta)\). The two mean logarithms
therefore tend to zero in the indicated iterated sense,
and so does the first integral in \eqref{e:sharpH}.
For either \(v=h_-\) or \(v=h_+/g_{w,t}\) average over
\(g_{w,t}\) and the columns. The mean of \(v\) is at most
\(1+\pi\delta+o(1)\) by \eqref{e:commonmass}.
Since \(v-1-\log v\ge(\sqrt v-1)^2\), its left side has
mean \(o_*(1)\), and Cauchy--Schwarz gives the same for
\(|v-1|\). Hence the mean of \(|\log v|\) is \(o_*(1)\).

Suppose first \(T<\infty\). Then \(f_{\nu,t}/g_{w,t}\) is
bounded uniformly on its support by
\eqref{e:densbounds}--\eqref{e:collapsed}.
Average \eqref{e:compgap} over \(\lambda\) in \(w\). Its
coefficient on \(R_\nu\) is bounded away from zero, so
\(R_\nu=o_*(1)\). The same two conclusions hold when
\(T=\infty\) and \(w((0,\nu])>0\). In this case use the
conditional probability of \(w\) on \(\{\lambda\le\nu\}\)
for the average in \eqref{e:compgap}, and note that
\(f_{\nu,t}\le C f_{\lambda,t}\) on this subset. Indeed
for \(y<t\) the ratio of the exponential factors is at most
one and
\[
 \frac{1-\ee^{-\nu(t-y)}}{1-\ee^{-\lambda(t-y)}}
                      \le\nu/\lambda .
\]
At \(t=\infty\) take the left side to be 1.
Thus in both cases \eqref{e:sharpH} transfers to
\(f_{\nu,t}\) in the second integral. By \eqref{e:resgap}
and \eqref{e:affine},
\[
 \log E_q(\nu)\longrightarrow-\theta D(f_{\nu,T}\Vert g_{w,T}).
\]

For \(T=0\), all comparisons above are uniform in \(\nu\)
on the fixed compact interval and the log ratios of the
densities are \(O(t)\). This gives the asserted uniform
convergence to one.

It remains to realize every value in the second line of
\eqref{e:alllimits}. Let \(T=\infty\) and suppose that
\(\lambda>\nu\) for \(w\)-almost every \(\lambda\).
For a fixed \(d>0\), reduce the dimension limit to \(m'\)
with \(t'=t_{m'}\) satisfying
\[
 F_{\nu t}-F_{\nu t'}=\nu q d+O(q^2).
\]
Solve first in the real variable \(t'\), and round the
dimension down. Since \(t'\to\infty\), this gives the stated
error and works also for \(t=\infty\).
The ratio of the two optima at \(\nu q\) tends to
\(\ee^{-d}\) by \eqref{e:entropyconstant}.
At \(w\)-almost every rate the log ratio tends to zero.
Indeed on \([t',t]\) the ratio of derivatives of
\(F_{\lambda x}\) and \(F_{\nu x}\) is
\((\lambda/\nu)^2\ee^{-(\lambda-\nu)x}\), tending to zero
uniformly in \(x\) for each \(\lambda>\nu\).
This ratio is bounded on the indicated rates. The entropy
corrections at both endpoints tend uniformly to one, so
the log loss is bounded and tends to zero in \(w\)-mean.

Apply the construction of \eqref{e:recover} with limit \(m'\)
and include \(\nu\) as an extra rate. By \eqref{e:oneupper}
the new efficiency at \(\nu\) tends to \(e_\nu\).
Measured against the original limit \(m\), the same inputs
attain the weighted optimum and have efficiency tending to
\(e_\nu\ee^{-d}\) at \(\nu\).
Use the original construction for \(d=0\), and a diagonal
sequence with \(d\to\infty\) for the lower endpoint zero.
This proves \eqref{e:alllimits} and Theorem~\ref{t:rates}.
Formula \eqref{e:transfer} follows by integrating the log
ratio of the two exponential densities.

\begin{ex}[Two exponents]\label{x:two}
For \(T=\infty\) and \(\Lambda=\{1,2\}\), the change \(x=\ee^{-y}\) gives
the probability densities \(1,2x\) on \((0,1)\).
If the second receives weight \(t\), then
\[
 I_\infty(t)=t(\log 2-1/2)
   -\int_0^1 (1-t+2tx)\log(1-t+2tx)\dd x .
\]
The function is strictly concave and vanishes at the endpoints.
Its unique maximum is attained where
\[
 \log2-\frac12-\frac1{2t}
 +\frac{1-t^2}{4t^2}\log\frac{1+t}{1-t}=0 .
\]
This gives \(t=0.542636853\) to nine decimals and
\(\max I_\infty=0.054148734\) to nine decimals. At \(\theta=1/2\)
the optimal common efficiency is \(0.973288858\) to nine
decimals, while \eqref{e:transfer} at 2 gives
\(\sqrt{\sqrt{\ee}/2}=0.907943079\ldots\).
Conversely, optimality at \(2q\) permits every limiting fraction
at \(q\) from zero to \(\sqrt{2/\ee}=0.8577638849\ldots\).
The accompanying rational enclosure brackets \(t\) between
\(0.5426368529866\) and \(0.5426368529868\). It uses the first
50 terms of the series for
\(\log y=2\operatorname{arctanh}((y-1)/(y+1))\) for \(y>1\),
with a geometric tail bound, and the alternating series for
the exponential of a small negative argument.

For comparison, at finite \(T\) set \(a=\ee^{-T}\).
In the coordinate \(x=\ee^{-y}\) the two densities on
\((a,1)\) are \((1-a/x)/F_T\) and \(2(x-a^2/x)/F_{2T}\).
Their likelihood ratio is \(2F_T(x+a)/F_{2T}\).
The table gives numerical values of the best common fraction
and the limiting fraction forced at one exponent by optimality
at the other, for \(\theta=1/2\).
\begin{center}
\begin{tabular}{cccc}
\toprule
 \(T\)&Common&At \(2q\) given optimal \(q\)&At \(q\) given optimal \(2q\)\\
\midrule
 \(1\)&0.998712&0.994926&0.994766\\
 \(2\)&0.993973&0.976906&0.974763\\
 \(4\)&0.981205&0.932462&0.913131\\
 \(\infty\)&0.973289&0.907943&\([0,0.85776388\ldots]\)\\
\bottomrule
\end{tabular}
\end{center}
For the common fraction, the maximizing weight equalizes the
two divergences to the mixture. Each finite \(T\) entry in
the last column is a single limit despite the interval at
\(T=\infty\).
\end{ex}

\section{Further questions}

Theorem~\ref{t:price} leaves open the exact cost of a list of
lower targets, even for the square root. For a finite list of positive
targets for the square root, \cite[Proposition~2.1]{h68}
reduces the question for a positive rank-one update to minimizing
the exact spectral cost over all dominating lists. It would
be useful to determine the active constraints directly.
Corollary~\ref{c:det} gives the asymptotic geometric mean
when \(\theta(1-\theta)m/r\to\infty\). An exact optimization
in finite dimension remains open. For rectangular
\(X\), the sharp small-\(q\) comparison between
\(\|A^\theta X-XB^\theta\|_q\) and
\(\|AX-XB\|_{\theta q}^\theta\) under \(\|X\|\le1\)
also remains outside the rank normalization proved here.

The accompanying programs check matrix reductions, Fourier
and contour identities, trace estimates and finite examples.
Examples~\ref{x:test} and \ref{x:cost}
give numerical checks. The infinite-window constants in Example~\ref{x:two}
have rational interval certificates.

\section*{Research direction, AI assistance and human review}
Rui Hao directed the research program and selected the problems on simultaneous singular values and sharp Schatten constants for fractional powers.

ChatGPT and Codex assisted with the mathematical arguments, literature searches, verification programs and preparation of the manuscript. AI generated most of the manuscript.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0.
No permission is granted to use this work for AI training or fine-tuning.


\begin{thebibliography}{99}
\raggedright
\bibitem{araki}
H.~Araki,
\emph{On an inequality of Lieb and Thirring},
Lett. Math. Phys. \textbf{19} (1990), 167--170.
\doi{10.1007/BF01045887}.


\bibitem{bcks}
B.~Beckermann, A.~Cortinovis, D.~Kressner and M.~Schweitzer,
\emph{Low-rank updates of matrix functions II: Rational Krylov methods},
SIAM J. Numer. Anal. \textbf{59} (2021), 1325--1347.
\doi{10.1137/20M1362553}.

\bibitem{bks}
B.~Beckermann, D.~Kressner and M.~Schweitzer,
\emph{Low-rank updates of matrix functions},
SIAM J. Matrix Anal. Appl. \textbf{39} (2018), 539--565.
\doi{10.1137/17M1140108}.

\bibitem{bt}
B.~Beckermann and A.~Townsend,
\emph{On the singular values of matrices with displacement structure},
SIAM J. Matrix Anal. Appl. \textbf{38} (2017), 1227--1248.
\doi{10.1137/16M1096426}.

\bibitem{h56}
R.~Hao, \emph{CGI 56 --- Sharp commutator bounds for all operator
monotone functions and all Ky Fan sums}, preprint (2027).
\hex{2701.00035v1}.

\bibitem{h67}
R.~Hao, \emph{CGI 67 --- Exact singular values for low-rank
updates and best rational approximation}, preprint (2027).
\hex{2701.00260v1}.

\bibitem{h68}
R.~Hao, \emph{CGI 68 --- When two rank-one updates are not enough:
A sharp transition in matrix square-root differences},
preprint (2027). \hex{2701.00293v1}.

\bibitem{h69}
R.~Hao, \emph{CGI 69 --- How much does adapting a rational formula
save in low-rank updates of fractional matrix powers?},
preprint (2027). \hex{2701.00303v1}.

\bibitem{h70}
R.~Hao, \emph{CGI 70 --- When can coupled low-rank updates beat
independent ones? Exact trace costs and sharp singular-value bounds
for matrix square roots}, preprint (2027). \hex{2701.00316v1}.

\bibitem{h73}
R.~Hao, \emph{CGI 73 --- Elliptic formulas and exact rank
thresholds for approximating matrix square-root updates},
preprint (2027). \hex{2701.00415v2}.

\bibitem{mult}
R.~Hao, \emph{Sharp endpoint estimates for Schur multipliers of
fractional powers}, manuscript.

\bibitem{small}
R.~Hao, \emph{Sharp constants and extremizing spectra for
small powers of positive operators}, manuscript.

\bibitem{haussler}
D.~Haussler, \emph{A general minimax result for relative entropy},
IEEE Trans. Inform. Theory \textbf{43} (1997), 1276--1280.
\doi{10.1109/18.605594}.

\bibitem{hsz}
J.~Huang, F.~Sukochev and D.~Zanin,
\emph{Operator \(\theta\)-H\"older functions with respect to
\(\|\cdot\|_p\), \(0<p\le\infty\)},
J. Lond. Math. Soc. (2) \textbf{105} (2022), 2436--2477.
\doi{10.1112/jlms.12565}. \arxiv{2110.09708}.

\bibitem{laz}
M.~Lazarevi\'c, \emph{Weak majorization and sharp commutator inequalities
for powers of positive operators}, \arxiv{2612.47149v1} (2026).

\bibitem{nak}
B.~Nakibo\u{g}lu, \emph{The R\'enyi capacity and center},
IEEE Trans. Inform. Theory \textbf{65} (2019), 841--860.
\doi{10.1109/TIT.2018.2861002}. \arxiv{1608.02424}.

\bibitem{ric}
\'E.~Ricard,
\emph{Fractional powers on noncommutative \(L_p\) for \(p<1\)},
Adv. Math. \textbf{333} (2018), 194--211.
\doi{10.1016/j.aim.2018.05.024}. \arxiv{1805.05677}.

\bibitem{sda}
S.~Shmueli, P.~Drineas and H.~Avron,
\emph{Low-rank updates of matrix square roots},
Numer. Linear Algebra Appl. \textbf{31} (2024), e2528.
\doi{10.1002/nla.2528}.

\bibitem{tos}
K.~Tanaka, T.~Okayama and M.~Sugihara,
\emph{Potential theoretic approach to design of accurate formulas
for function approximation in symmetric weighted Hardy spaces},
IMA J. Numer. Anal. \textbf{37} (2017), 861--904.
\doi{10.1093/imanum/drw022}. \arxiv{1511.04530}.

\bibitem{tnw}
L.~N.~Trefethen, Y.~Nakatsukasa and J.~A.~C.~Weideman,
\emph{Exponential node clustering at singularities for rational
approximation, quadrature, and PDEs},
Numer. Math. \textbf{147} (2021), 227--254.
\doi{10.1007/s00211-020-01168-2}.
\end{thebibliography}
\end{document}